\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[margin=1.12in,top=1in,bottom=1.06in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem,fancyhdr}
\usepackage{pgfplots}
\pgfplotsset{compat=1.16}
\definecolor{link}{HTML}{005B68}
\definecolor{warm}{HTML}{98462D}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
  pdftitle={The cost of incentives and information in utilitarian voting},
  pdfauthor={Joshua Nunley},pdfkeywords={ordinal voting, utilitarian distortion, strategyproofness, normalization}]{hyperref}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}

\newcommand{\D}{\mathcal D}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ssum}{\mathsf S}
\newcommand{\Rng}{\mathsf R}
\newcommand{\Bal}{\mathsf B}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries The cost of incentives and information in utilitarian voting}
\author{Joshua Nunley}
\date{\small December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
How much welfare can a voting rule guarantee from rankings alone? Consider two kinds of rule. One sees all the ballots and must make sincere ranking optimal for each voter. The other sees only each candidate's frequency at each rank and all head-to-head totals, and can choose any lottery from those tables. We prove that the two classes have the same sharp leading distortion, even when one rule must meet several welfare guarantees at once. A fixed lottery over ranks attains the common leading tradeoff for any finite collection of symmetric norm normalizations.

With three candidates under unit range the costs separate. Rank counts alone achieve the unrestricted optimum $10-6\sqrt2\approx1.51472$. The optimal strategyproof distortion over all electorate sizes is $1.58333666269\ldots$. A fixed point determines one rule with this uniform guarantee. We certify its feasibility by computer. A rational linear program gives an optimal truthful rule for each electorate size. For $n\ge4000$ voters the optimal welfare fraction exceeds the uniform guarantee by at most $8/n^2$.

As the number $m$ of candidates grows, one unrestricted rule simultaneously attains the sharp ratios $1.0921056\ldots\sqrt m$ under unit sum and $\sqrt{2m}$ under unit range. Under either restriction the separate optima grow as $\sqrt{m\log m/2}$ and $(9/16)^{1/3}m^{2/3}$. Meeting both requires relaxing the two optima by a common factor of $1.3438342\ldots$. When the common normalization may be any power norm, the sharp cost of competing with each power's optimum is a factor of $1.0371057\ldots$ for unrestricted rules and asymptotic to $\sqrt{\log m}/\log\log m$ under either restriction. We also characterize unrestricted voting when voters use different norms.

\smallskip
\noindent OpenAI Codex contributed substantially to the proofs and drafted the manuscript. Section~\ref{sec:checks} describes its role and the checks.
\end{abstract}

\section{Introduction}

A voter likes three candidates equally well and dislikes all the others. How much weight does this voter give to each of the three? If voters divide a fixed unit of utility among the candidates, the answer is $1/3$. If a favorite is worth one and a least favorite zero, the answer is one. A voter who likes just one candidate gives that candidate one unit under either convention. The choice of units changes the relative weight of these two voters in the welfare calculation.

A voting rule that sees only rankings learns neither how many candidates a voter likes nor how intensely. It can still approximate the welfare of the best candidate. The worst ratio of optimal welfare to expected winner welfare is its \emph{distortion}. A central question in implicit utilitarian voting is how small this ratio can be, allowing any randomized rule. For each of the two conventions, called \emph{unit sum} and \emph{unit range}, we know the order of growth in the number of candidates. We ask for the sharp constants and whether the same voting rule can attain both.

Two restrictions are particularly natural. A rule may have to give voters an incentive to rank sincerely. Or an election may release tables of counts, losing the record of which names appeared together. A count of first and second places for each candidate, for example, does not specify whose supporters placed a given candidate second. The first restriction limits how a rule responds to the reports. The second limits what the rule can learn from them. Can either class guarantee more welfare than the other? As the number of candidates grows, a lottery over ranks attains the sharp leading guarantee for both classes. With three candidates the restrictions already differ. Under unit range, counts at each rank suffice to choose an optimal lottery on every profile. Two elections with eight voters force every truthful rule to do strictly worse on at least one of them.

\subsection{Results}

Let $m$ be the number of candidates. The number of voters is arbitrary. Rules take complete rankings as input and return a lottery over the candidates, except that Section~\ref{sec:short} also determines the sharp strategyproof bounds for every truncated ballot length. In particular, the ballots do not report a utility scale. Write
\begin{equation}\label{eq:constant}
 C=\frac12\int_0^\infty \frac{e^{-t}}{1+t}\,\dd t
   =0.2981736811\ldots,\qquad
 \kappa=2\sqrt C=1.0921056380\ldots .
\end{equation}

\begin{theorem}[Optimal distortion]\label{th:main}
The infimum over voting rules of worst-case distortion is asymptotic to the entry in the corresponding cell of Table~\ref{tab:main}. The upper bounds hold uniformly over electorate sizes. Each entry is attained to leading order by a polynomial-time rule.
\end{theorem}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}lcc@{}}
\toprule
Rules & Unit sum & Unit range\\
\midrule
All randomized rules & $\kappa\sqrt m$ & $\sqrt{2m}$\\
Strategyproof rules & $\sqrt{m\log m/2}$ & $(9/16)^{1/3}m^{2/3}$\\
\bottomrule
\end{tabular}
\caption{Sharp equivalents as $m\to\infty$. Logarithms are natural. Each unit-range entry also holds for binary utilities and for the larger class of balanced utilities defined in Section~\ref{sec:model}.}
\label{tab:main}
\end{table}

For unrestricted rules the separate upper bounds in the table hold even at finite $m$. The error in the unit-sum equivalent is bounded by an absolute constant. A short recursion computes the leading term for a family of utility restrictions interpolating between unit sum and balanced utilities.

\begin{theorem}[One rule under both normalizations]\label{th:both}
One randomized rule attains both first-row entries of Table~\ref{tab:main} to leading order. For the second row the smallest common multiplicative relaxation is $1.3438342\ldots$. More precisely, a strategyproof rule can guarantee distortion at most
\[
 (s+o(1))\sqrt{m\log m/2}
 \quad\text{and}\quad
 (r+o(1))(9/16)^{1/3}m^{2/3}
\]
under unit sum and unit range respectively if and only if some $0<B<1$ satisfies
\begin{equation}\label{eq:front}
 B+\frac{1}{4Bs^2}+\frac{4}{27B^2r^3}\le 1.
\end{equation}
Here $s,r$ are fixed positive constants.
\end{theorem}

Each term on the left of~\eqref{eq:front} is a probability in the attaining construction. The first buys a uniform lottery. The other two buy two ways to use a randomly chosen voter's ranking. One assigns probability proportional to reciprocal rank through about $\sqrt m$ positions. The other decreases quadratically to zero over about $m^{1/3}$ positions. We show that every strategyproof rule must allocate at least the indicated amounts to these tasks, even if it also uses pairwise votes. Figure~\ref{fig:front} displays the resulting tradeoff.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[
 width=.62\textwidth,height=.42\textwidth, xmin=0,xmax=1.04,ymin=0,ymax=1.06,
 axis lines=left,xlabel={Unit-sum performance},ylabel={Unit-range performance},
 tick label style={font=\small},label style={font=\small},
 xtick={0,.25,.5,.75,1},ytick={.25,.5,.75,1},
 tick align=outside,clip=false]
\addplot[fill=link!10,draw=none,domain=0:1,samples=161,variable=\t]
 ({sqrt(4*(.5+\t/6)*(2-3*(.5+\t/6)))},{(27/4*(.5+\t/6)^2*(2*(.5+\t/6)-1))^(1/3)}) \closedcycle;
\addplot[link,thick,domain=0:1,samples=161,variable=\t]
 ({sqrt(4*(.5+\t/6)*(2-3*(.5+\t/6)))},{(27/4*(.5+\t/6)^2*(2*(.5+\t/6)-1))^(1/3)});
\draw[warm,dashed] (axis cs:0,0)--(axis cs:1,1);
\fill[warm] (axis cs:.74414,.74414) circle (2pt);
\node[anchor=east,font=\small,text=warm] at (axis cs:.724,.70) {$.7441\ldots$};
\node[font=\small,text=link] at (axis cs:.53,.24) {attainable};
\end{axis}
\end{tikzpicture}
\caption{Each coordinate is the guaranteed welfare fraction divided by its best strategyproof value, in the limit. The axes are $1/s$ and $1/r$. The diagonal meets the frontier at the best common fraction.}
\label{fig:front}
\end{figure}

\subsection{The same leading loss from two restrictions}

The position matrix records how often each candidate was placed at each rank. Each entry concerns a single name. A head-to-head total sums over all pairs of ranks in the appropriate order. The input contains no separate count for each pair of ranks, although for three names the two tables together determine the full profile up to voter labels. A rule that receives these two tables can choose any lottery as a function of their entries. It need not be truthful.

\begin{theorem}[Incentives and information]\label{th:equalintro}
Every leading guarantee in the second row of Table~\ref{tab:main}, including the tradeoff in~\eqref{eq:front}, remains sharp for arbitrary rules given both tables. A rule using the position matrix alone attains these leading guarantees.
\end{theorem}

The qualification about leading terms matters. With three candidates and eight voters under unit range, the sharp distortion from the position matrix is $3/2$, the same as with complete ballots. Requiring strategyproofness raises it to $19/12$. Section~\ref{sec:three} derives the separation. Over all electorate sizes the corresponding values are $10-6\sqrt2$ and $1.58333666269\ldots$. Appendix~\ref{sec:exact} shows how two families of profiles determine the optimal pairwise adjustment for the truthful rule. For each electorate we give a rational linear program for an optimal truthful rule and certify the first twenty-four values (Proposition~\ref{prop:finite-lp}). For $n\ge4000$ voters, the best truthful welfare fraction exceeds the uniform guarantee by at most $8/n^2$ (Theorem~\ref{th:finite-rate}). At eight voters we can even determine the minimum number of equally likely tickets needed to implement each optimum (Corollary~\ref{co:tickets}).

Theorem~\ref{th:tables} proves the asymptotic equivalence in a more general form. For example, normalize each voter's utility vector by its power norm $(\sum_j u_j^p)^{1/p}$, with $p=\infty$ denoting the maximum. The two familiar scales occur at the endpoints. We allow the convention to be unknown to the voting rule and common to the electorate. For each power we compare the rule to the best rule in the same class that knows the convention. How large a common factor is necessary to cover all powers at once?

\begin{center}
\begin{tabular}{lcc}
\toprule
Rule class & Two endpoints & All powers\\
\midrule
Complete rankings & $1+o(1)$ & $1.03710577\ldots+o(1)$\\
Strategyproof or limited to the tables & $1.3438342\ldots+o(1)$ & $\sim\sqrt{\log m}/\log\log m$\\
\bottomrule
\end{tabular}
\end{center}
Theorems~\ref{th:unknown} and~\ref{th:fullprice} give these comparisons. The right column allows the power to change with $m$. The most costly powers approach one, although the rule can handle the two endpoints together at bounded cost. In the complete-ranking row the two endpoints use the unit-range convention that a voter's minimum utility is zero. All limiting statements for norms hold whether or not a final zero is required.

Theorem~\ref{th:anynorm} handles symmetric norms even if the normalization itself changes with the number of names, or voters in one election use different norms. In particular, allowing every voter to use her own power gives the same leading unrestricted loss as requiring everyone to use unit range. The price in the table answers a different question. There we compare with the optimum for each common power separately. Another application, Corollary~\ref{cor:topnorm}, gives a transition at $k\sim1.9265573\ldots\sqrt m$ when each voter's top $k$ utilities sum to one.

\subsection{How the proofs work}

Consider a candidate in third place. Under unit sum this candidate is worth at most $1/3$ to the voter. A lottery already assigning sufficient probability to the first three candidates has met its obligation to that voter in a comparison with this candidate. The cost of any remaining shortfall is at most $1/3$ times its size. We apply this observation to every rival for the welfare maximum. A minimax argument reduces the resulting system of constraints to a quadratic optimization on one ordered list. Its value gives the sharp constant.

For the converse, the weights on that list determine a profile. Put the candidates into groups and let each voter place one candidate from each group in the leading positions. The group sizes balance the welfare that a lottery can obtain against a family of possible utility assignments. This reverses the calculation behind the upper bound. The construction also explains why treating just the first few positions symmetrically misses the unit-sum constant.

The simultaneous result uses the largest first-place share. When this share is large, a plurality winner has appreciable welfare under unit range. When it is small, we can omit the first rank from the shortfall calculation at negligible cost. This second case yields an inequality that holds for the two normalizations together. For strategyproof rules, the probabilities attached to positions must be fixed before seeing the profile. Two families of elections then force conflicting uses of those probabilities.

\subsection{Related work}

Boutilier et al.~\cite{bout} study optimal lotteries for a given profile and the worst-case distortion of voting rules under unit sum. Ebadian, Kahng, Peters and Shah~\cite{ekps} determine the order $\Theta(\sqrt m)$ for unrestricted randomized rules. Their upper bound of $2\sqrt m$ applies to all balanced utilities. At the end of Appendix~E.1 they ask how close the two-candidate constant $3/(2\sqrt2)=1.06066\ldots$ is to the asymptotic unit-sum constant. Equation~\eqref{eq:constant} answers this question. We use their distinction between the guarantee for a given profile and the worst value over all profiles.

Ebadian, Filos-Ratsikas, Latifian and Shah~\cite{efls} give a compact linear program for an optimal unit-sum lottery on a given profile. They also optimize randomized positional scoring rules numerically for small candidate sets. The distinction matters here. One could use a profile optimizer to attain our unit-sum bound. Our linear programs are sufficient conditions that let us control the worst profile analytically and impose several guarantees on one lottery.

Bhaskar, Dani and Ghosh~\cite{bdg} establish the order $\Theta(\sqrt{m\log m})$ for truthful ordinal rules under unit sum. Their proof already identifies the role of reciprocal rank. For unit range, Filos-Ratsikas and Miltersen~\cite{fm} give the $\Omega(m^{2/3})$ distortion lower bound for truthful ordinal rules. Lee~\cite{lee} gives a matching order using a mixture of first-choice voting and a uniform choice from a short prefix of a random ballot. Our lower bounds use the characterization of anonymous neutral strategyproof rules due to Barber\`a~\cite{barbera}, as in~\cite{ekps}. We determine the leading constants and the probability tradeoff between the two objectives.

Gkatzelis, Latifian and Shah~\cite{gls} study rules that perform well under both utilitarian and metric distortion. Here both objectives use utilitarian welfare. A change of normalization alters interpersonal weights while leaving each individual ranking unchanged.

The companion study of joint rank counts~\cite{jointtables} determines the leading loss from recording the ranks of sets of candidates under unit sum. The case of one name at a time under unit sum gives one endpoint of Theorem~\ref{th:equalintro}. Here a different construction puts the hard instances for all the specified scales on the same observable tables. We use the cyclic correction of that study to preserve every comparison total.

\section{Model and notation}\label{sec:model}

There are $m\ge2$ candidates and $n\ge1$ voters. Voter $i$ reports a strict order. Write $r_i(a)$ for the rank of candidate $a$ and $P_i(a)$ for the prefix ending at $a$, including $a$ itself. The voter's utility vector is nonnegative and weakly decreasing along the ranking. Ties in utility can be ordered arbitrarily. Our main domains are
\begin{itemize}
\item \emph{unit sum} ($\Ssum$), where $\sum_a u_i(a)=1$,
\item \emph{unit range} ($\Rng$), where the maximum is one and the minimum zero, and
\item \emph{balanced} ($\Bal$), where $u_i(a)\le1$ and $\sum_a u_i(a)\ge1$.
\end{itemize}
Binary utility means a nonempty proper prefix worth one and the rest zero. The ballot reveals no cutoff. Binary utilities suffice for our unit-range lower bounds. For unit sum and unit range one can require strict utility differences without changing the worst-case suprema, by approximation with strictly decreasing vectors in the same domain.

Write $\E_i$ for the mean over voters, $w_a=\E_i u_i(a)$ and $w(p)=\sum_a p_a w_a$ for the welfare of a lottery $p$. Let $U$ denote the uniform lottery. A rule $f$ may depend on $m$ and $n$. Its distortion $D_m(f,\D)$ is the supremum of $\max_a w_a/w(f)$ over all electorate sizes, profiles and consistent utilities in $\D$. A zero denominator gives infinite distortion. The same rule is evaluated separately in each domain when we ask for simultaneous guarantees. All voters in an evaluation follow the specified normalization. In the larger balanced domain voters can use different scales within its bounds.

A rule is \emph{strategyproof} if no voter can increase her expected utility by changing her ranking, for any fixed reports of the other voters and any consistent utility. In all our main domains this is equivalent to requiring that no misreport increase the probability assigned to any true prefix. Indeed, prefix indicators or positive multiples of them lie in the domain, and every decreasing utility is a nonnegative linear combination of prefix indicators and a constant.

\section{From a single ballot to all profiles}\label{sec:one}

It is convenient to buy probability mass before normalizing it. A nonnegative measure $\mu$ of total mass $M$ that satisfies $w(\mu)\ge d\,w_a$ for every rival $a$ gives distortion at most $M/d$ after division by $M$. Here $d$ is a positive target. For simultaneous guarantees we may specify a different target $d_\ell$ in each of finitely many domains $\ell$.

Suppose the utility at rank $j$ in domain $\ell$ is at most $g_{\ell j}$ and that a known lottery $v$ guarantees $w(v)\ge p_0>0$ in every domain. We can always take $v=U$, $p_0=1/m$ in the balanced domain. Set $X_j=\sum_{k=1}^j x_k$ for a nonnegative list $x$. Define
\begin{equation}\label{eq:ballot}
 F_m=\max_{x\ge0}\ \sum_{j=1}^m x_j
                \max_\ell g_{\ell j}(d_\ell-X_j)_+ .
\end{equation}
A list can be stopped before the first term with $X_j\ge\max_\ell d_\ell$, so a maximum exists.

\begin{lemma}[A sufficient lottery]\label{lm:lot}
For any $L>0$ there is a measure $y\ge0$ of mass $L$ such that
\begin{equation}\label{eq:lp}
 \E_i\,g_{\ell,r_i(a)}(d_\ell-y(P_i(a)))_+\le F_m/L
                 \qquad\text{for all $a,\ell$}.
\end{equation}
Adding $(F_m/(Lp_0))v$ to $y$ gives all the target guarantees. The resulting mass can therefore be taken at most $2\sqrt{F_m/p_0}$. One can find a measure of at most this mass by a linear program without evaluating $F_m$.
\end{lemma}

\begin{proof}
For each voter the shortfall $d_\ell u_i(a)-u_i(y)$ is bounded above by the integrand in~\eqref{eq:lp}. Indeed, every candidate in the prefix is worth at least $u_i(a)$ to that voter. The claim about adding mass follows by averaging.

The left sides in~\eqref{eq:lp} are convex in $y$. By minimax, it suffices to bound their weighted average against each probability vector $q_{a\ell}$, choosing $y$ after seeing the weights. For completeness, the set of simultaneously achievable upper bounds on the left sides is closed, convex and upward closed. A separating hyperplane at an infeasible common bound would thus supply nonnegative weights summing to one that violate the weighted claim.

Set $q_a=\sum_\ell q_{a\ell}$ and respond with $y_a=Lq_a$. On a ballot $a_1,\ldots,a_m$, put $x_j=Lq_{a_j}$. Its weighted shortfall is at most
\[
 \sum_j q_{a_j}\max_\ell g_{\ell j}(d_\ell-X_j)_+\le F_m/L .
\]
This holds ballot by ballot. Minimize $L+F_m/(Lp_0)$ to obtain the stated mass. To compute a rule, minimize $B+\sum_a y_a$ over $B,y\ge0$ subject to~\eqref{eq:lp} with right side $Bp_0$. Each positive part can be replaced by a nonnegative variable bounded below by its argument. Return $(Bv+y)/(B+\sum_a y_a)$.
\end{proof}

The response $y=Lq$ is a proof device. The voting rule solves one linear program from the ballots. Its number of variables and constraints is linear in $nm$ for fixed domain count. With rational inputs the program has polynomial bit complexity. Real constants in an asymptotic guarantee can be approached by rational approximations, as made explicit below.

\subsection{The recursion for one domain}

Take $d=1$ and nonincreasing caps $1\ge g_1\ge\cdots\ge g_m>0$. Write $C_m(g)$ for~\eqref{eq:ballot} in this case. For $g_j=1$ the identity
\begin{equation}\label{eq:flat}
 \sum_j x_j(1-X_j)= X_m-\tfrac12 X_m^2-\tfrac12\sum_j x_j^2
\end{equation}
gives $C_m(1)=m/(2(m+1))$, attained at $x_j=1/(m+1)$. In general the following recursion replaces the quadratic program.
\begin{lemma}\label{lm:recursion}
Starting with $V_{m+1}=0$, compute
\begin{equation}\label{eq:back}
 V_j=\frac{g_j^2}{4(g_j-V_{j+1})}\qquad(j=m,m-1,\ldots,1).
\end{equation}
Then $C_m(g)=V_1$. For $1\le r<m$,
\[
 0\le C_m(g)-C_r(g)\le \frac{1}{2(r+1)}.
\]
\end{lemma}
\begin{proof}
If $1-X_{j-1}=z$, the optimal value from $j$ onward is $z^2 V_j$ by scaling. With $z=1$ maximize $g_j x(1-x)+(1-x)^2 V_{j+1}$ over $0\le x\le1$. The tail value $V_{j+1}$ is at most $g_j/2$ by~\eqref{eq:flat}. The maximum gives~\eqref{eq:back} and leaves fraction $g_j/(2(g_j-V_{j+1}))$ for the next step. For two tail values differing by $\Delta\ge0$ with larger value at most $g_j/2$, subtraction in~\eqref{eq:back} bounds the new difference by $\Delta/(1+2\Delta/g_j)\le\Delta/(1+2\Delta)$. Starting from at most $1/2$ at $r+1$ proves the claim.
\end{proof}

\subsection{Turning weights into elections}\label{sec:groups}

For the reverse inequality, suppose every domain allows these two kinds of utility at each $j$:
\begin{enumerate}[label=(\roman*)]
\item equal utility $1/j$ on the first $j$ candidates and zero elsewhere,
\item equal utility $g_{\ell j}$ on the first $j$ candidates and zero elsewhere.
\end{enumerate}
Assume $1/j\le g_{\ell j}\le1$. The next lemma will be used both for one domain and for competing guarantees. Unit range requires a separate lower bound since (i) may fail.

\begin{lemma}[Candidate groups]\label{lm:groups}
Fix $1\le r<m$ and let $F=F_r$ be the first $r$ positions of~\eqref{eq:ballot}. There is a maximizing list $x$ and a choice of domain $\ell_j$ per position with
\begin{equation}\label{eq:ident}
 e_j=g_{\ell_j j},\quad
 D_i=\sum_{j=i}^r e_j x_j,\qquad
 \sum_{j=1}^r d_{\ell_j} e_j x_j=2F,\qquad
 \sum_{i=1}^r x_i D_i=F.
\end{equation}
Let $\sigma>0$, $k_i=1+\lceil\sigma D_i\rceil$, $K=\sum_i k_i$ and $f=m-K$. If $f>0$ and
\begin{equation}\label{eq:size}
 \sigma^2 F+\sigma X_r\le f+r,
\end{equation}
then on some profile every lottery $p$ admits a domain $\ell$, consistent utilities and a candidate $a$ with $d_\ell w_a\ge 2\sigma F w(p)$ and $w_a>0$.
\end{lemma}
\begin{proof}
Choose a maximizing list with no mass at a zero-payoff position. Fix an attaining domain at each positive position. On rescaling the entire list by $t$ and omitting the positive parts, the objective becomes
\[
 t\sum_j d_{\ell_j}e_j x_j-t^2\sum_j e_j x_j X_j .
\]
It is bounded by $F$ for all $t\ge0$ and equals $F$ at one. Differentiation gives~\eqref{eq:ident} since $\sum_j e_jx_jX_j=\sum_i x_iD_i$.

Form $r$ disjoint candidate groups of sizes $k_i$ and a pool of $f$ other candidates. Each ballot begins with one member of each group in order, then lists the pool, then all remaining group members. The choice within each group is uniform over voters. These are finite frequencies, realizable for example by cycling each group over a common multiple of their sizes.

For each candidate $a$ in group $j$ consider one possible utility profile in domain $\ell_j$. Voters who list $a$ in position $j$ assign utility $e_j$ through that position. All other voters split one unit equally over the first $f+r$ names. All utilities outside the indicated prefixes vanish. The welfare of $a$ in this profile is $e_j/k_j$.

Weight this comparison by $x_j$ for \emph{each} member of group $j$. The sum of the weighted targets $d_{\ell_j}w_a$ is $2F$. We compute how much welfare a lottery can obtain in the same weighted sum. For every ballot the total comparison weight is $M=\sum_j k_j x_j$, and $X_r$ of it uses the short prefixes. Every pool candidate therefore has weighted welfare
\[
 b=\frac{M-X_r}{f+r}\le\frac{\sigma F+X_r}{f+r}\le\frac1{\sigma}.
\]
A member of group $i$ has weighted welfare $(b+D_i)/k_i$, since it contributes only on the $1/k_i$ fraction of ballots where it occurs early. This is at most $1/\sigma$ by the choice of $k_i$. Every lottery thus earns at most $1/\sigma$ in total, proving the ratio claim.
\end{proof}

\begin{theorem}[Rank caps]\label{th:cap}
Suppose utilities are balanced and capped at rank $j$ by $g_j\in[1/j,1]$ with $g$ nonincreasing. Suppose both prefix assignments (i) and (ii) are allowed. The optimal distortion lies between
\[
 2\sqrt{m C_m(g)}-O(m^{1/4})
 \qquad\text{and}\qquad
 2\sqrt{m C_m(g)},
\]
with an absolute implied constant, even for caps depending on $m$.
\end{theorem}
\begin{proof}
The upper bound is Lemma~\ref{lm:lot}. Take $r=\lfloor m^{1/4}\rfloor$ and $F=C_r(g)$ in Lemma~\ref{lm:groups}. Since $X_r\le1$ and $\sum_i D_i=\sum_j jg_jx_j\le r$, it suffices to have $\sigma^2F+(r+1)\sigma+r\le m$ and $K<m$. The positive root is $\sqrt{m/F}-O(r)$ uniformly because $1/4\le F\le1/2$. Then $K\le \sigma r+2r=o(m)$. Use Lemma~\ref{lm:recursion} to replace $C_r(g)$ by $C_m(g)$ in the leading term.
\end{proof}

For example, if the sum of a voter's utilities lies between one and $T\in[1,m]$ and each utility is in $[0,1]$, take $g_j=\min(1,T/j)$. Every such budget has a computable sharp leading term. With $T=1$ the recursion begins with the reciprocal-rank caps. With $T=m$ it gives the constant caps. The latter bound is sharp even with the much more restrictive binary utilities, as shown in Section~\ref{sec:range}.

\section{The two normalizations}

\subsection{Unit sum and the exponential integral}\label{sec:sum}

\begin{proposition}\label{pr:sum}
For unit sum the optimal distortion is between $\kappa\sqrt m-O(1)$ and $\kappa\sqrt m$.
\end{proposition}

\begin{proof}
The cap at rank $j$ is $1/j$. We first evaluate the supremum over lists of any length. Let $T$ be an exponential random variable of mean one and set
\[
 Y=T/(1+T),\qquad x_j=\E Y^j\quad(j\ge0).
\]
Then $x_0=1$ and $\sum_{j\ge1}x_j=\E T=1$. We claim
\begin{equation}\label{eq:station}
 D_i=\sum_{j\ge i}x_j/j=x_{i-1}-x_i,\qquad iD_i=1-X_i .
\end{equation}
Integrating the derivative of $(t/(1+t))^i$ against $e^{-t}$ gives $x_{i-1}-2x_i+x_{i+1}=x_i/i$. Sum this identity over $i$ from the desired index to infinity to obtain the first equality. For the second, sum $j(D_j-D_{j+1})=x_j$ from $j=i$ onward. The result is $iD_i+\sum_{j>i}D_j=iD_i+x_i$, giving the claim. The boundary term vanishes since $jD_j\le\sum_{k\ge j}x_k$.

For a summable list $z$ write $Z_j=\sum_{i\le j}z_i$ and define
\[
 Q(z)=\sum_{j\ge1} z_jZ_j/j
      =\frac12\sum_{j\ge1}\frac{z_j^2}{j}
       +\frac12\sum_{j\ge1}\frac{Z_j^2}{j(j+1)} .
\]
The second identity is summation by parts. In the objective $\sum_j z_j/j-Q(z)$ the coefficient of a perturbation at $x$ in coordinate $i$ is $(1-X_i)/i-D_i=0$. Expanding the quadratic thus shows that replacing $x$ by any summable $z$ reduces the objective by $Q(z-x)$. Lists in~\eqref{eq:ballot} can be stopped before the positive part is needed. Truncations of $x$ approach its value. Consequently the supremum is
\[
 \frac12\sum_{j\ge1}x_j/j
   =\frac12\E\log(1+T)
   =\frac12\int_0^\infty e^{-t}(1+t)^{-1}\,\dd t=C.
\]
Here the first equality uses stationarity under rescaling, and the last is integration by parts.

For the finite lower bound use $r=\lfloor\sqrt m\rfloor$ in Lemma~\ref{lm:groups}, with the finite optimizer. Now $\sum_i D_i=X_r\le1$. Hence $K\le\sigma+2r$ and it suffices to solve $C_r(g)\sigma^2+2\sigma+r=m$. This gives $\sigma=\sqrt{m/C_r(g)}-O(1)$, with $K<m$ for large $m$. The truncation error from Lemma~\ref{lm:recursion} costs only $O(1)$ in distortion. The upper bound follows from Lemma~\ref{lm:lot}.
\end{proof}

The first two weights in the limiting list are $.40365\ldots$ and $.21095\ldots$. The weights decline strictly and infinitely many are positive. In particular, every fixed truncation has strictly smaller value. The associated hard elections use groups of different sizes even though the ranks themselves have no cardinal meaning.

\subsection{Unit range and binary utilities}\label{sec:range}

\begin{proposition}\label{pr:range}
For any domain between binary and balanced utilities the optimal distortion lies between $\sqrt{2m}-O(m^{1/4})$ and $\sqrt{2m}$.
\end{proposition}
\begin{proof}
The upper bound uses $g_j=1$ and~\eqref{eq:flat}. For the converse, put $r=\lfloor m^{1/4}\rfloor$ and $K=\lceil r\sqrt{m/2}\rceil$. Designate $K$ candidates as rivals. Every ballot starts with a uniformly chosen nonrival and continues with $r$ uniformly ordered distinct rivals. Complete the rankings arbitrarily. As throughout, uniform choices describe finite frequencies and can be realized by listing each possibility equally often.

For any designated rival $a$, let voters approve the prefix through $a$ if it appears in the leading $r$ rival positions, and just the first candidate otherwise. Thus $w_a=r/K$. Average these comparisons over uniform $a$. Each nonrival has welfare $1/(m-K)$. By symmetry, each rival has average welfare $r(r+1)/(2K^2)$, since the mean number of approved rivals is $\sum_{j=1}^r j/K$. A lottery earns at most the larger of these two quantities on average. Dividing $r/K$ by that maximum gives the result.
\end{proof}

\section{When one lottery suffices}\label{sec:sim}

Let $a=1/\kappa$ and $b=1/\sqrt2$ in this section. We seek one measure of mass $\sqrt m+o(\sqrt m)$ meeting targets $a$ under unit sum and $b$ under unit range. The following inequality controls what happens after the first position.

\begin{lemma}\label{lm:tail}
For any $b\le a\le\sqrt2 b$, any $x_j\ge0$ indexed by $j=2,\ldots,m$, and $X_j=\sum_{k=2}^j x_k$,
\begin{equation}\label{eq:tail}
 \sum_{j=2}^m x_j\max\{(a-X_j)/j,\ b-X_j,\ 0\}\le b^2/2 .
\end{equation}
\end{lemma}
\begin{proof}
Discard the tail starting at $X_j\ge a$. Compare the sum to the area under $(b-t)_+$ on $[0,\infty)$. If the second term in the maximum always wins, the right-endpoint rectangles fit under this curve. Otherwise let $j$ be the first positive step at which the first term wins strictly. Write $\delta=a-b$, $Y=X_j-x_j$ and $Z=X_j$. Then
\[
 Z>b-\delta/(j-1)\ge b-\delta\ge\sqrt2\,\delta.
\]
Prior steps end at or below $b$, and their rectangles lose half the sum of the squared step lengths against the area. On $[Y,\infty)$ use the upper envelope
\[
 G(t)=\max\{(a-t)/j,\ b-t,\ 0\}
\]
for this and all subsequent steps. Relative to $(b-t)_+$, the total extra area on $[0,\infty)$ is $\delta^2/(2(j-1))$ by integrating the two triangles on either side of $b$. The rectangle on $[Y,Z]$ loses at least $x_j^2/(2j)$ against $G$, since $G$ decreases at slope of magnitude at least $1/j$ up to $Z$. By Cauchy--Schwarz the losses combined are at least
\[
 \frac12\left(\sum_{k=2}^{j-1}x_k^2+\frac{x_j^2}{j}\right)
 \ \ge\ \frac{Z^2}{4(j-1)}
 \ \ge\ \frac{\delta^2}{2(j-1)} .
\]
They pay for the entire extra area.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:both} for unrestricted rules]
Let $P$ be the highest first-place share. If $P>m^{-2/3}$, buy two measures and add them. For unit sum, target $a$ costs at most $\sqrt m$ by Proposition~\ref{pr:sum}. Under unit range the candidate with share $P$ guarantees welfare at least $P$. Using this candidate in Lemma~\ref{lm:lot} instead of the uniform lottery gives target $b$ at cost at most $b\sqrt{2/P}\le m^{1/3}$.

If $P\le m^{-2/3}$, drop first-place terms in~\eqref{eq:lp} for both domains. Apply the same proof with $v=U$ and both sets of constraints. Removing first-place probability from the cumulative sums can only increase the shortfall bound. Lemma~\ref{lm:tail} applies, since $1/4\le C\le1/2$. The cost is at most $2\sqrt{m b^2/2}=\sqrt m$. The omitted contribution is at most $aP$ for each rival and is covered by adding $maP\le m^{1/3}$ units of uniform mass. Normalize the resulting measure in either case. In fact, the same two-domain program using all the original constraints can only improve on these certificates if it also allows the plurality winner as a baseline for the unit-range constraints.
\end{proof}

\subsection{Why the lower bound on a favorite matters}

A balanced voter may assign very little utility even to a favorite. The extra freedom changes the joint result despite leaving the separate unit-range constant unchanged.

\begin{proposition}\label{pr:portfolio}
For a finite collection of domains consisting of balanced utilities and satisfying the assumptions of Lemma~\ref{lm:groups}, take fixed infinite cap lists restricted to their first $m$ entries. A single rule can have $D_m(f,\ell)\le (1+o(1))\sqrt m/d_\ell$ for every $\ell$ if and only if $\sup_m F_m\le1/4$. In particular, no rule simultaneously attains the separate unit-sum and balanced optima to leading order.
\end{proposition}
\begin{proof}
Every ballot has total utility at least one, so the uniform lottery has welfare at least $1/m$. Taking $p_0=1/m$ in Lemma~\ref{lm:lot} proves sufficiency. If $F_r>1/4$ for fixed $r$, take $\sigma=\sqrt{m/F_r}-O(1)$ with a sufficiently large constant in Lemma~\ref{lm:groups}. Then $K=O(\sqrt m)$ and~\eqref{eq:size} holds. The weighted distortion is at least $2\sqrt{m F_r}-O(1)$, a contradiction.

For the final claim take the unit-sum and balanced targets $a,b$ above. Choose $x_1=a-b$ and split $b-x_1$ equally over arbitrarily many subsequent positions. Use unit sum at the first position and the balanced cap at the remaining positions. The objective tends to
\[
 x_1(a-x_1)+\tfrac12(b-x_1)^2=\tfrac12 b^2+\tfrac12(a-b)^2>1/4 .
\]
\end{proof}

\section{Strategyproof voting}\label{sec:sp}

Write $h=m^{1/3}$. We will work with the guaranteed fraction of optimal welfare, the reciprocal of distortion. Call $(\eta,\xi)$ \emph{attainable} when there is a sequence of strategyproof rules with
\begin{equation}\label{eq:attain}
 \liminf_{m\to\infty}\frac{\sqrt{m\log m}}{D_m(f,\Ssum)}\ge\eta,
 \qquad
 \liminf_{m\to\infty}\frac{h^2}{D_m(f,\Rng)}\ge\xi .
\end{equation}
We allow either coordinate to be zero, which places no requirement on its domain.

\begin{theorem}[Strategyproof frontier]\label{th:front}
A nonnegative pair is attainable if and only if there are $B,H,A\ge0$ with $B+H+A=1$ and
\begin{equation}\label{eq:region}
 \eta^2\le8BH,\qquad \xi^3\le12B^2 A .
\end{equation}
Necessity holds even if the second guarantee is tested only on binary utilities. Sufficiency holds even if it is required on all balanced utilities.
\end{theorem}

Optimizing $BH$ gives $\eta=\sqrt2$ at $B=H=1/2$. Optimizing $B^2 A$ gives $\xi=(16/9)^{1/3}$ at $B=2/3$, $A=1/3$. This proves the second row of Table~\ref{tab:main} once we establish Theorem~\ref{th:front}. Substitution of $\eta=\sqrt2/s$ and $\xi=(16/9)^{1/3}/r$ gives~\eqref{eq:front}. For $s=r=\rho$ the condition reduces to
\[
 \max_{0\le B\le1}\left\{B^2(1-B)-B/(4\rho^2)\right\}
       \ \ge\ 4/(27\rho^3).
\]
At equality the maximizing $B$ is $(1+\sqrt{1-3/(4\rho^2)})/3$. The unique threshold for $\rho\ge1$ is $1.3438342006\ldots$, with $B=0.58821727\ldots$.

\subsection{Construction}

For nonincreasing nonnegative numbers $s_1,\ldots,s_m$, an amount $\sum_j s_j$ of probability can be assigned by choosing a voter uniformly and giving the candidate at her rank $j$ mass $s_j$. This is strategyproof by the rearrangement inequality. It remains so under mixtures with other such rules and the uniform lottery.

Fix $B>0$, $H,A\ge0$ with $B+H+A=1$. Let $k=\lfloor\sqrt m\rfloor$, $L_k=\sum_{j=1}^k1/j$ and $c=(12B^2 A)^{1/3}$. Use mass $B$ on the uniform lottery and the following rank weights:
\begin{equation}\label{eq:rule}
 s_j=\frac{H\,\one_{\{j\le k\}}}{jL_k}+\frac1h S(j/h),
 \qquad
 S(t)=\frac{(c-Bt)_+^2}{4B}.
\end{equation}
Put any remaining mass on the uniform lottery. The formula is feasible since $S$ is decreasing and its integral over $[0,\infty)$ is $c^3/(12B^2)=A$. The second term in the sum over ranks is a right-endpoint sum for that integral. In a rational implementation one may round both lists downward to multiples of $m^{-3}$ and return the residual mass to the uniform lottery. This costs at most $2m^{-3}$ in the probability of any given rival and does not affect the limits.

\lab{Unit sum.} Let $a$ maximize welfare and write $z=w_a$. Each voter's value for $a$ is at most $1/r_i(a)$. Thus the harmonic part gives $a$ probability at least $H(z-1/k)/L_k$. Counting the uniform contribution and the contribution of $a$ from this part gives
\begin{equation}\label{eq:harm}
 \frac{w(f)}{z}\ \ge\ \frac{B}{mz}+\frac{H(z-1/k)}{L_k}
 \ \ge\ 2\sqrt{\frac{BH}{mL_k}}-\frac{H}{k L_k}.
\end{equation}
Since $L_k\sim(\log m)/2$, this gives the first coordinate. The estimate also works on balanced ballots if $z$ is replaced by the mean of $\min\{u_i(a),1/r_i(a)\}$, for any candidate $a$. Only the rank cap on the counted utility and total utility at least one were used.

\lab{Unit range.} Write $v_i=u_i(a)$, $r_i=r_i(a)$ and $z=\E_i v_i>0$. Denote the average with weights $v_i$ by $\E_v$. Since the favorite is worth one, the utility sum on this ballot is at least $1+(r_i-1)v_i$. Counting the uniform part and the contribution of $a$ from the quadratic part gives
\begin{align}
 \frac{w(f)}{z}
 &\ge \frac{B}{m}\left(\frac1z+\E_v(r_i-1)\right)
                +\frac{z}{h}\E_v S(r_i/h) \notag\\
 &\ge \frac1{h^2}\E_v\left[B r_i/h+2\sqrt{B S(r_i/h)}\right]
       -\frac{B}{m}
 \ \ge\ \frac{c}{h^2}-\frac{B}{m} .\label{eq:quad}
\end{align}
The second line uses the arithmetic--geometric mean inequality separately at each position. The identity $2\sqrt{B S(t)}=(c-Bt)_+$ explains the squared taper.

\lab{Balanced utilities.} Split each $u_i(a)$ into $e_i=\min\{u_i(a),1/r_i\}$ and $v_i=u_i(a)-e_i$. The sum on this ballot is at least $\max\{1,r_i u_i(a)\}\ge1+(r_i-1)v_i$. Thus~\eqref{eq:quad} guarantees welfare at least $(c/h^2-B/m)\E_i v_i$, also valid when the mean is zero. To cover $e_i$, mix the rule with a fraction $m^{-1/12}$ of the rule having $B=H=1/2$. By~\eqref{eq:harm} the latter portion alone contributes at least a constant times $m^{-1/12}\E_i e_i/\sqrt{m\log m}$. This exceeds $c\,\E_i e_i/h^2$ for sufficiently large $m$. The mixture preserves both limiting coordinates. This proves sufficiency.

\subsection{What can a strategyproof rule do?}

For fixed $m,n$, average the rule over independent permutations of voters and candidates, undoing the permutation of candidates on its output. Each relabeling preserves the welfare guarantees and strategyproofness, so the symmetrized rule does too. By Barber\`a's characterization in the form of~\cite[Proposition~C.6]{ekps}, an anonymous neutral strategyproof rule is a mixture of a point-voting scheme and a supporting-size scheme. The latter selects a uniform pair and chooses within that pair based on its vote counts. We need only the following consequence:
\begin{equation}\label{eq:sp}
 f(a)=\E_i s_{r_i(a)}+p(a),\qquad
 s_1\ge\cdots\ge s_m\ge0,\quad
 \sum_j s_j\le1,\quad 0\le p(a)\le 2/m .
\end{equation}
The list includes the mixture weight and is independent of the profile. The term $p(a)$ can depend on the profile. A candidate can be chosen by the second scheme only when included in the pair.

The next two arguments use the \emph{same} list in~\eqref{eq:sp}. This is important because a rule can change its list with the electorate size. For each sufficiently large $m$ put
\[
 k_0=\left\lfloor\frac{\sqrt m}{\log m}\right\rfloor,\quad
 I_m=\{j:h/\log m\le j\le h\log m\},\quad
 W=\lfloor m^{9/10}\rfloor,\quad M=m-1-W.
\]
There is a special candidate $a$, an auxiliary set of $W$ candidates and a main set of $M$ candidates. Take $n=m\,WM$. Each group of voters in the constructions has share a multiple of $1/m$. Inside it, cycle through the two candidate sets so that a specified block from either set has uniform frequencies in every position. For instance, cycle the order within each set using all pairs of cyclic shifts. Unspecified positions are always filled with the remaining names. The constructions need no random sampling.

For large $m$, $I_m\subseteq\{2,\ldots,k_0\}$. Define
\[
 B_m=1-\sum_{j=2}^{k_0}s_j,\qquad
 A_m=\sum_{j\in I_m}s_j,\qquad
 H_m=\sum_{\substack{2\le j\le k_0\\j\notin I_m}}s_j .
\]
These three numbers sum to one. Take a subsequence along which they converge to $B,A,H$. We credit the entire residual probability to $B_m$, including all first-place weight and the whole pairwise component. This upper bound on what can reach the main set is sufficient for both arguments.

\subsection{Forcing the harmonic allocation}

The ranks in $\{2,\ldots,k_0\}\setminus I_m$ have total reciprocal weight $L\sim(\log m)/2$. Indeed the excluded interval costs only $O(\log\log m)$. There is a rank $r$ in the remaining set with
\[
 r s_r\le H_m/L .
\]
Fix any $t>0$. Set $\alpha$ equal to $rt\sqrt{\log m/m}$ rounded up to a multiple of $1/m$. We have $\alpha=o(1)$ uniformly in $r$ and $z=\alpha/r\sim t\sqrt{\log m/m}$. Construct a unit-sum election as follows.
\begin{itemize}
\item A fraction $\alpha$ put $a$ in position $r$, with $r-1$ main candidates above it. They split their utility equally over the first $r$ positions.
\item The others rank $k_0$ auxiliary candidates first, then $J-k_0$ main candidates, with $J=\lfloor m^{4/5}\rfloor$. They split their utility equally over the first $J$ positions and rank $a$ last.
\end{itemize}
Now $w_a=z$. Every main candidate has welfare at most $1/M=(1+o(1))/m$. Each auxiliary candidate has welfare at most $k_0/(JW)=o(1/m)$. At least $(1-\alpha)(1-B_m)$ of the winning probability goes to the auxiliary set. By~\eqref{eq:sp} and $s_m\le1/m$,
\[
 f(a)\le\alpha s_r+3/m\le zH_m/L+3/m .
\]
Consequently
\[
 \frac{w(f)}{z}\le \frac{z H_m}{L}+\frac3m+\frac{B_m+o(1)}{mz}.
\]
The optimum is at least $z$. Multiply by $\sqrt{m\log m}$ and take the subsequence limit to obtain $\eta\le 2tH+B/t$ for every $t>0$. Its infimum is $\sqrt{8BH}$, also when either allocation vanishes.

\subsection{Forcing the quadratic allocation}

Use the same sets and electorate. For each $r\in I_m$ and $y>0$ let $\alpha$ be $y/h$ rounded up to a multiple of $1/m$.
\begin{itemize}
\item A fraction $\alpha$ approve the first $r$ candidates, with $a$ in position $r$ after $r-1$ main candidates.
\item The others approve only a main candidate in first place. They put auxiliary candidates in positions $2$ through $k_0$ and $a$ last.
\end{itemize}
Thus $w_a=\alpha$. Auxiliary candidates have zero welfare. A main candidate has welfare at most $(1+\alpha(r-1))/M$, and at most $B_m+\alpha$ of the probability can reach the main set. Since $f(a)\le\alpha s_r+3/m$, we obtain
\begin{equation}\label{eq:force}
 \xi-o(1)\le h^2\frac{w(f)}{\alpha}
 \le y h s_r +B_m\left(\frac1y+\frac rh\right)+o(1).
\end{equation}
The errors are uniform for $r/h$ in any fixed compact subinterval of $(0,\infty)$ and $y$ in any such subinterval. In particular the rounding in the first term costs at most $h^2/m$.

Suppose $\xi>0$ and take $\beta>B$. For any $0<d<T<\xi/\beta$ use $y=2\beta/(\xi-\beta r/h)$ on $d\le r/h\le T$. This stays in a compact positive interval. Since eventually $B_m\le\beta$,~\eqref{eq:force} gives
\[
 h s_r\ge \frac{(\xi-\beta r/h)^2}{4\beta}-o(1).
\]
All these ranks lie in $I_m$ eventually. Summing and taking the subsequence limit shows $A\ge\int_d^T(\xi-\beta t)^2/(4\beta)\,\dd t$. Let the endpoints tend to zero and $\xi/\beta$, respectively. We obtain $A\ge\xi^3/(12\beta^2)$. Sending $\beta$ down to $B$ proves $\xi^3\le12B^2 A$, including the implication that $B$ must be positive when $\xi$ is. This completes the proof of Theorem~\ref{th:front} and hence of Theorems~\ref{th:main} and~\ref{th:both}.

\section{How far down the ranking must a strategyproof rule look?}\label{sec:short}

Borodin et al.~\cite[Section~3]{bhls} determine the unit-sum order for unrestricted rules with short ballots. Their truncated harmonic construction uses decreasing rank scores and hence is strategyproof. Here we seek the sharp leading distortion under this incentive constraint, for both utility scales and all ballot lengths.

Suppose a rule sees only the first $t$ names in order on each ballot. We continue to require strategyproofness for every true order and every consistent utility vector. Equivalently, the induced rule on full rankings is strategyproof and ignores everything below $t$. Write $D^{\rm sp}_{m,t}$ for the optimal distortion in the indicated domain. We give two different ballot length requirements.

\begin{theorem}[Short ballots]\label{th:short}
As $m\to\infty$, the following statements hold uniformly over $1\le t\le m$.
\begin{enumerate}
\item Under unit sum put $c=\sqrt{m/\log m}/(t+1)$. Then
\[
     D^{\rm sp}_{m,t}(\Ssum)
          \sim \frac{\sqrt{c^2+2}+c}{2}\sqrt{m\log m}.
\]
\item Under unit range put $\tau=(t+1)/m^{1/3}$. Then
\[
     D^{\rm sp}_{m,t}(\Rng)
          \sim m^{2/3}\begin{cases}
               1/\tau+\tau^2/12 & \tau\le 6^{1/3},\\
               (9/16)^{1/3} & \tau\ge 6^{1/3}.
          \end{cases}
\]
The second formula holds also for binary utilities on the full ordinal strategyproof class.
\end{enumerate}
\end{theorem}

For unit sum, keeping the leading constant requires $t/\sqrt{m/\log m}\to\infty$. For unit range a fixed multiple of $m^{1/3}$ suffices. The upper bounds use only the uniform lottery and a rule sampling one voter. The lower bounds allow the full class in~\eqref{eq:sp}.

\begin{proof}
We work along subsequences on which the relevant length parameter has a limit, possibly zero or infinity. We first record a common lower bound when $t<m$. Give the rule uniformly distributed prefixes. For a fixed name $a$ complete the first $t+1$ positions to include it, adding a uniformly chosen unused name if it is already present. Give all of these positions equal positive utility, zero elsewhere, using the normalization in question. Averaging over uniform $a$ gives each name the same expected utility, so some completion forces distortion at least $m/(t+1)$. We use this bound for short lengths with $t+1<m$.

\lab{Unit sum.} Write $l=\sqrt{\log m/m}$, so $c=1/(l(t+1))$. Suppose first that $c$ has a finite limit $c_0$. Use uniform probability $B$ and harmonic probability $1-B$ through rank $r_0=\min(t,\lfloor\sqrt m\rfloor)$. For $z$ the mean utility of the optimum, put $y=z/l$. The harmonic part covers at least $(z-1/(r_0+1))_+$ in the estimate~\eqref{eq:harm}. Therefore
\[
    \sqrt{m\log m}\,\frac{w(f)}z
     \ge\frac B y+\frac{(1-B)\log m}{L_{r_0}}
                     \left(y-\frac1{l(r_0+1)}\right)_+ .
\]
The limiting expression is $B/y+2(1-B)(y-c_0)_+$. Put
\[
          y_*=(c_0+\sqrt{c_0^2+2})/2,\qquad
          B=\frac{2y_*^2}{1+2y_*^2}.
\]
Then the minimum is $1/y_*$ at $y_*$, by differentiation and $2(y_*-c_0)=1/y_*$. The minima converge because the coefficients converge and both tails outside a fixed compact interval have strictly larger values.

For the matching lower bound, $c_0=0$ follows already from the full-ballot theorem. Let $0<c_0<\infty$. In the construction forcing the harmonic allocation, take $W=\lfloor m/(\log m)^{1/4}\rfloor$, keep $k_0$ as before, and let $B_m=1-\sum_{j\le k_0}s_j$. Choose a rank $r\le k_0$ with $rs_r\le(1-B_m)/L_{k_0}$. In particular $k_0<t$ eventually. Use a fraction $\alpha$ of voters equal to $r(y_*-c_0)l$ rounded up to a multiple of $1/m$. They put $a$ at $r$ after main names and split their unit through $r$. The remaining voters put $k_0$ auxiliary names first, then $t-k_0$ main names, then $a$, and split their unit through $t+1$. Use the uniform cycles of the previous construction.

The rule gives the same answer if all these latter voters report $a$ last on a completion. Hence
\[
       z=w_a=\alpha/r+(1-\alpha)/(t+1)\sim y_*l,
       \qquad f(a)\le\alpha s_r+3/m.
\]
An auxiliary name has welfare at most $k_0/((t+1)W)=o(1/m)$, and the main set gets at most $B_m+\alpha$ probability. Every main name is worth at most $1/M$. It follows that
\[
       \sqrt{m\log m}\,\frac{w(f)}{w_a}
       \le 2(1-B_m)(y_*-c_0)+B_m/y_*+o(1)
       =1/y_*+o(1).
\]
The completion used to bound the probability does not change the utilities in this calculation.

If $c\to\infty$, use harmonic mass $H=(t+1)^2 L_t/m=o(1)$ through $t$ and uniform mass $B=1-H$. The lower bound on the welfare fraction is
$B/(mz)+H(z-1/(t+1))_+/L_t$.
It is minimized at $1/(t+1)$ since its derivative to the right is nonnegative. The common lower bound finishes this case.

\lab{Unit range.} Suppose $\tau\to\tau_0$ with $0<\tau_0<\infty$. With $h=m^{1/3}$ choose a uniform portion $B>0$ and use the quadratic scores of~\eqref{eq:quad} through rank $t$ with $A=1-B$. For unseen ranks the first term $B r_i/h$ in the bracket of~\eqref{eq:quad} alone is at least $B\tau$. Consequently the limiting scaled fraction is at least
\[
             \min\{(12B^2(1-B))^{1/3}, B\tau_0\}.
\]
For necessity use $B_m$ of the full-ballot quadratic lower bound and pass to a limit $B$. That proof still gives the first restriction. To obtain the second, let $\alpha$ be $h^{-1/2}$ rounded up to a multiple of $1/m$. A fraction $\alpha$ put $t$ main names first and then $a$, approving through $a$. The others approve only their favorite, a main name, with auxiliary names in positions $2$ through $k_0$ and $a$ last. Complete the first group's ballots with $a$ last just for evaluating the rule. Then $f(a)\le3/m$, the auxiliary set has zero utility, and each main candidate has welfare at most $(1+\alpha t)/M$. Hence
\[
      h^2\frac{w(f)}{w_a}\le 3h^2/m+
              h^2(B_m+\alpha)\frac{1+\alpha t}{M\alpha}
                 \ \longrightarrow\ B\tau_0
\]
for the upper bound on the right. Maximizing the minimum gives $B=12/(12+\tau_0^3)$ for $\tau_0^3\le6$ and $B=2/3$ thereafter. The latter allocation also proves the case $\tau\to\infty$ since its nonzero scores are eventually all reported.

Finally if $\tau\to0$, use probability $H=t(t+1)^2/m=o(1)$ to draw a uniform name among a random voter's first $t$ and use uniform mass $B=1-H$ otherwise. Let $v$ be the contribution to optimal mean welfare $z$ from voters listing the optimum. The mean total utility is at least $\max\{1,(t+1)(z-v)\}$. The selected welfare is at least $B/m$ and also at least
\[
                  B(t+1)(z-v)/m+H v z/t .
\]
The first bound suffices when $z\le1/(t+1)$, and the second gives at least $B(t+1)z/m$ otherwise. This matches the common lower bound.
\end{proof}

A single implementation can use the observed $m,t$ throughout. For unit sum set $B$ using the displayed formula for $y_*$ with the current $c$. When $c\to\infty$ this gives $(1-B)/B=1/(2y_*^2)\ge(1-o(1))(t+1)^2L_t/m$, since $y_*/c\to1$ and $L_t\le \log t+1$. Thus both portions of the lottery are at least $1-o(1)$ times their counterparts in the short-length proof. For unit range use the quadratic prescription with the current $\tau$ for $t\ge m^{1/6}$, using the uniform top-$t$ prescription below that length. In the first case even when $\tau\to0$ the term $B/m$ lost in~\eqref{eq:quad} is negligible relative to $B(t+1)/m$.

\section{When information and incentives have the same cost}\label{sec:tables}

A rule can be limited by the information it receives or by the incentives it must respect. For instance, a rule observing each candidate's frequency at each rank could adjust its scores after seeing the entire table. It could make the adjustment depend on all pairwise majorities, including their margins. Such choices need not be strategyproof. Nevertheless, a fixed lottery over ranks can match the best worst-case performance of every such procedure to leading order. The equivalence extends to requiring several guarantees from the same rule.

\subsection{Normalizations and the price of a rank}

Take any finite collection of norms $N_\ell$ invariant under permutations and changes of signs, normalized by $N_\ell(e_1)=1$. Utilities are nonnegative and $N_\ell(u)=1$. We may additionally require the last utility to be zero. The collection, norms and positive targets $d_\ell$ can depend on $m$. One rule must work separately under each normalization. Write
\[
 a_{\ell j}=N_\ell(\one_{\{1,\ldots,j\}}),\quad
 g_{\ell j}=1/a_{\ell j},\quad e_{\ell j}=j-a_{\ell j}.
\]
For a power norm of order $p\in[1,\infty]$ we have $a_j=j^{1/p}$, with $1/\infty=0$. This includes unit sum and, with the last value zero, unit range. Replacing a coordinate by zero is a convex average of sign changes. Consequently $a_j$ increases weakly, by at most one at each step, and $e_j$ increases weakly as well. Dropping $\ell$, for the value $v$ at rank $j$ we have
\begin{equation}\label{eq:normfacts}
 0\le v\le g_j,\qquad \sum_i u_i\ge 1+e_j v .
\end{equation}
Here the sum is over candidates. The cap follows by coordinatewise monotonicity, again from convex averaging. Subtract $v$ from each of the first $j$ coordinates. The norm of the residual is at most its coordinate sum, so $1\le a_jv+\sum_i u_i-jv$. Both bounds are attained by the uniform prefix of height $g_j$ whenever $j<m$.

Let $J=\lfloor\sqrt m\rfloor$. For $B>0$ define
\begin{equation}\label{eq:prices}
 s_j(B)=\max_\ell\frac{m g_{\ell j}}{4B}
                  \left(d_\ell-\frac{B e_{\ell j}}m\right)_+^2,\qquad
 T_m=\min_{B>0}\left(B+\sum_{j=1}^J s_j(B)\right).
\end{equation}
The optimization is convex and one-dimensional. The price $s_j$ is nonincreasing in $j$. Define the cost of a rule to be $\max_\ell d_\ell D_m(f,\ell)$.

\begin{theorem}[The same frontier]\label{th:tables}
The infimum cost in each of the following classes is $(1+o(1))T_m$, uniformly in the choices above.
\begin{enumerate}[label=(\roman*)]
\item Fixed nonincreasing randomized rank scores, independent of the profile.
\item All ordinal strategyproof rules with complete rankings.
\item All randomized rules given the full position matrix, with or without every head-to-head total.
\end{enumerate}
The lower bound in (iii) uses only utilities constant on a proper prefix and zero below. It allows the rule to know the electorate size. The upper bound uses only the first $J$ rank counts and a uniform lottery.
\end{theorem}

The classes have the same asymptotic guarantees. Their behavior on an individual profile can differ. In (ii), requiring truthfulness for all utilities in a single one of these domains already enforces ordinal strategyproofness, since the domain includes a positive multiple of every proper prefix indicator. After symmetrizing as in~\eqref{eq:sp}, Barber\`a's representation~\cite{barbera,ekps} makes every rule in (ii) a rule of type (iii). Conversely the construction in (i) belongs to both other classes. It therefore suffices to prove an upper bound for (i) and a lower bound for (iii).

\subsection{Buying probability with scores}

Rescale all $d_\ell$ by a common factor so $T_m=1$, using homogeneity in $(B,d)$. Fix a minimizing $B$. It is positive and at most one. Put $d_*=\max_\ell d_\ell$. Uniformly,
\begin{equation}\label{eq:small-target}
                 d_*=O(1/\sqrt{m\log m}).
\end{equation}
Indeed if $d_*\ge m^{-2/3}$ then for $j\le m^{1/4}$ the positive part for this target is at least $d_*/2$. Use $g_{\ell j}\ge1/j$ in~\eqref{eq:prices} and sum.

Give mass $B$ to the uniform lottery and scores $s_j(B)$ through $J$ to a uniformly chosen voter's ranking. Fix one domain and a rival of mean welfare $z>0$. On a ballot write $j$ for its rank and $v$ for its utility. With scores zero beyond $J$, the mean welfare of this measure is at least
\[
 \frac Bm+\E_i\left[\frac Bm e_jv+z s_j(B)\right].
\]
On each ballot with $v>0$, allocating $Bv/(mz)$ of the baseline to that ballot inside the expectation gives, per unit $v$,
\[
 \frac{B}{mz}+\frac{B e_j}{m}+\frac{z s_j(B)}v
 \ \ge\ \frac{B e_j}{m}+2\sqrt{\frac{B s_j(B)}{m g_j}} .
\]
This is at least $d_\ell$ through rank $J$. At later ranks it also suffices when $e_j\ge j/2$, by~\eqref{eq:small-target} and $B\ge1/2$ proved below. Otherwise $v\le 2/j$. Adding uniform mass $2m d_*/J=o(1)$ covers all remaining shortfalls. Normalize the resulting measure.

\subsection{One set of tables, many possible winners}

For the converse it is useful to interpret the prices in~\eqref{eq:prices} as gains from grouping candidates. For each $j$ the price equals
\begin{equation}\label{eq:price-dual}
 \max_{\ell,k\ge0}\left\{d_\ell k-\frac Bm
                \left(a_{\ell j}k^2+e_{\ell j}k\right)\right\},
\end{equation}
where $\ell$ ranges over the available domains and $k$ is real. Put $C_j(k)=a_{\ell j}k^2+e_{\ell j}k$ for the selected domain. The maximizing $k$ for that domain is
\[
                  \frac{(m d_\ell/B-e_{\ell j})_+}{2a_{\ell j}} .
\]
At a minimizing $B$, one can mix tied maximizers separately at each rank so that $\sum_j\E C_j(k)=m$. This follows by taking the left and right derivatives, since each active branch has derivative $-C_j(k)/m$. At an optimum the price is $Ba_{\ell j}k^2/m\le BC_j(k)/m$, hence $1-B\le B$. This proves the bound used above.

Each active cost is $O(m/\log m)$ by the displayed formula and~\eqref{eq:small-target}. Select one maximizer per rank, starting at the least cost and changing to the greatest cost one rank at a time until just before the sum would exceed $m$. The total cost is $m-o(m)$ and $\sum_j d_{\ell_j} k_j=1-o(1)$ by~\eqref{eq:price-dual}. Drop rank one, round down to integers, and discard groups smaller than $(\log m)^{1/4}$. Rank one costs $O(1/\log m)$ in the target sum and all remaining losses are at most $Jd_*(1+(\log m)^{1/4})=o(1)$. Thus
\begin{equation}\label{eq:table-groups}
 \sum_j C_j(k_j)\le m,\qquad \sum_j d_{\ell_j} k_j=1-o(1).
\end{equation}
Only retained ranks figure in sums from now on. The total number of active names $K=\sum_j k_j$ is $o(m)$ by Cauchy--Schwarz since $\sum_j k_j^2\le m$.

Give each rank $j$ a disjoint group of $k_j$ active names. The other $m-K$ names are fillers. Put $\epsilon=1/\min_j k_j=o(1)$. With probability $1-\epsilon$, draw one member of each group uniformly for its specified position. With probability $\epsilon$ leave all these positions vacant. Call this the reference placement. A candidate $a$ in group $j$ has probability $\alpha_j=(1-\epsilon)/k_j\le\epsilon$ of appearing.

In the experiment for $a$, remove $a$ on every occurrence in the reference placement, leaving its slot vacant. Place it instead at $j$ on mass $\alpha_j$ of the originally vacant ballots. Now $a$ has exactly the same frequency at $j$, and is isolated from all active names whenever placed there. No other placement frequency changes. In every experiment inject unused active names uniformly into the final $K$ positions and permute fillers uniformly through all remaining slots. The position matrices agree, since a name's probability of reaching the final block depends only on its original placement probability. Each completed law differs from the completed reference by at most $2\epsilon$ in total variation, by the coupling just described.

\lab{Making the comparisons agree.}
We recall the cyclic adjustment from the joint rank construction~\cite{jointtables}. Write the difference between an experiment and the reference as $\Delta^+-\Delta^-$, where each positive measure has mass $e\le2\epsilon$. Let $T$ average over cyclic shifts and $U'$ reverse the order. Add
\[
              T\Delta^-+U'T\Delta^+
                   +(4\epsilon-2e)\,\mathcal U
\]
where $\mathcal U$ is uniform over rankings. All added positions are uniform. For ranks $r_a,r_b$ in one order the fraction of shifts placing $a$ above $b$ is $\one_{\{r_a<r_b\}}+(r_a-r_b)/m$. The last term sums to zero on the signed difference by equality of positions. Thus every comparison becomes its reference total plus $2\epsilon$, before dividing by the common total mass $1+4\epsilon$. All probabilities are rational, so a common finite electorate realizes every experiment exactly.

\lab{Forcing the welfare bound.}
Work with unnormalized totals. In the experiment for $a$ use domain $\ell_j$. On the isolated occurrences give the first $j$ names value $1/a_{\ell_j j}$ each. On every other ballot, including every added ballot, give just the favorite value one. Rank one is always a filler before correction. Weight this experiment by $a_{\ell_j j}/\alpha_j$. The weighted welfare of its rival is at least one. Thus the weighted sum of target welfares is at least $1-o(1)$ by~\eqref{eq:table-groups}.

Before correction, each active name earns total weighted welfare exactly one, from its own experiment alone. By filler symmetry each filler's total is at most
\[
 \frac1{m-K}\sum_j k_j
       \left(\frac{a_{\ell_j j}}{\alpha_j}+j-a_{\ell_j j}\right)
 \le \frac{\sum_j C_j(k_j)}{(1-\epsilon)(m-K)}
 \le 1+o(1).
\]
Indeed, the experiment has total utility one on ordinary ballots and $j/a_{\ell_j j}$ on the isolated fraction. The correction adds $4\epsilon\sum_j k_j a_{\ell_j j}/(m\alpha_j)=o(1)$ to each name. A rule on the tables must give the same lottery throughout. Its weighted welfare is at most the largest column sum, $1+o(1)$. Comparing with the weighted targets proves the lower bound and Theorem~\ref{th:tables}.

\subsection{Every fixed collection of power norms}\label{sec:power}

For a power norm write $\beta=1/p$ and $h_\beta=m^{1/(3-\beta)}$. For $\beta<1$ define
\[
        I_\beta=\frac14\int_0^1 t^{-\beta}(1-t)^2\,\dd t
           =\frac1{2(1-\beta)(2-\beta)(3-\beta)} .
\]
The scale at $\beta=1$ has a logarithmic correction.

\begin{corollary}[Power norms]\label{co:power}
Consider any fixed finite set of distinct $\beta\in[0,1]$. Take targets
\[
 d_\beta=c_\beta h_\beta/m\quad(\beta<1),
 \qquad d_1=c_1/\sqrt{m\log m}.
\]
The limiting optimal cost in each class of Theorem~\ref{th:tables} is
\[
 \min_{B>0}\left\{B+\frac{c_1^2}{8B}
       +\sum_{\beta<1} I_\beta
                   \frac{c_\beta^{3-\beta}}{B^{2-\beta}}\right\}
\]
with absent coordinates omitted. A cost at most one characterizes the attainable scaled welfare fractions. In particular the two-table rule and the truthful rule have the same entire frontier~\eqref{eq:region} for unit sum and unit range.
\end{corollary}
\begin{proof}
For $\beta=1$ summation gives the harmonic term. For $\beta<1$ a rank's contribution to~\eqref{eq:prices} before the maximum is
\[
 \frac{(j/h_\beta)^{-\beta}}{4B h_\beta}
 \left(c_\beta-B(j-j^\beta)/h_\beta\right)_+^2 .
\]
For fixed $B$ this is a Riemann sum with bounded support after rescaling. Its integrable singularity at zero gives the stated integral by first excluding $j<\delta h_\beta$ and then sending $\delta$ to zero. Distinct exponents below one use disjoint intervals $[\delta h_\beta,Mh_\beta]$ eventually for fixed positive $\delta,M$. These finitely many intervals contribute $o(1)$ to the harmonic sum divided by $\log m$. Thus the sum of the maxima has the same limit as the sum of all terms. Convergence is uniform on compact positive $B$ intervals by the same estimates. With at least one positive target, minimizers stay in such an interval by monotonicity of the price sum and its limiting divergence as $B\downarrow0$.

For $\beta=0$ the term is $c_0^3/(12 B^2)$. Taking $c_1=\eta$, $c_0=\xi$ proves the final assertion. For a single $\beta<1$ alone the largest attainable coefficient satisfies
\[
 c_\beta^{3-\beta}
   =\frac{(2-\beta)^{2-\beta}}{I_\beta(3-\beta)^{3-\beta}},
 \qquad B=\frac{2-\beta}{3-\beta}.
\]
The optimal distortion is consequently asymptotic to $m^{(2-\beta)/(3-\beta)}/c_\beta$.
\end{proof}

The single rank distribution that attains these bounds can use the maximum of the price schedules. Requiring simultaneous performance at distinct fixed power norms below $\beta=1$ costs their sum to leading order because the ranks receiving appreciable probability lie on different scales. A shared uniform part benefits every normalization.

\subsection{When the power is entirely unknown}\label{sec:continuum}

Suppose the rule is compared, at each power, with the best strategyproof rule that knows the power. Denote that optimal distortion by $D^*_m(p)$. Any fixed finite set of powers costs a bounded factor by mixing the separate rules. The answer changes when every intermediate power must be covered.

\begin{theorem}[Unknown power]\label{th:unknown}
For each of the three rule classes in Theorem~\ref{th:tables},
\[
 \inf_f\ \sup_{1\le p\le\infty}
               \frac{D_m(f,p)}{D^*_m(p)}
 \ \sim\ \frac{\sqrt{\log m}}{\log\log m}.
\]
The power is fixed throughout an election. The statement allows it to vary with the number of candidates.
\end{theorem}

This loss comes from powers tending to one. For them the score on each individual rank is small, but the relevant parts of the rankings move enough to force a common rule to use them all.

\begin{proof}
Write $L=\log m$, $q=1-1/p$, $h(q)=m^{1/(2+q)}$. Define $c_m(q)$ by setting the single-domain minimum~\eqref{eq:prices} equal to one at target $c_m(q)h(q)/m$. By Theorem~\ref{th:tables} these targets are uniformly $(1+o(1))/D^*_m(p)$. They are continuous in $q$ by homogeneity and minimization on a compact interval for fixed $m$. For a compact continuum of norms with continuous targets, the same theorem applies with maxima over this continuum. Indeed its upper bound uses the same monotone scores. For its lower bound only a maximal and a minimal cost among tied branches at each of finitely many ranks are needed. Equivalently, at the minimizing $B$ one can retain just these branches. Their one-sided derivatives still straddle zero, preserving the minimum.

We need two estimates, uniform on their indicated intervals. Put $q_0=L^{-1/3}$. Then
\begin{equation}\label{eq:poweruniform}
 c_m(q)^2=O(q+1/L)\quad(0\le q\le1),\qquad
 c_m(q)\sim c(q):=
 \left(\frac{(1+q)^{1+q}}{I_{1-q}(2+q)^{2+q}}\right)^{1/(2+q)}
                       \quad(q_0\le q\le1).
\end{equation}
To see the first estimate, at the single-scale minimizer $1/2\le B\le1$ a target $c h/m$ has price at rank $j$
\[
       \frac1{4Bh}\,(j/h)^{q-1}
                \big(c-B(j-j^{1-q})/h\big)_+^2.
\]
If $c<1/L$ the estimate holds. Otherwise sum through $\lfloor h/(2L)\rfloor$ to get a lower bound of order
$c^2(2L)^{-q}\min(L,1/q)$, which by itself loses a factor for larger $q$. For a uniform bound instead sum through $\lfloor h\min(c,1)/2\rfloor$. Integral comparison gives a lower bound of order $c^2\min(c,1)^q\min(L,1/q)$ since $\log h\ge L/3$. Thus $c^{2+q}=O(q+1/L)$ for $c\le1$ and $c$ is bounded in all cases. The first estimate follows since $q\log(1/(q+1/L))$ is bounded.

For the second estimate substitute $c=c(q)$, which is bounded and satisfies $c(q)^2\sim q$ at zero. On $j<\sqrt h$ the total price is $O(h^{-q/2}/q)=o(1)$ uniformly. Beyond this point the multiplier $1-j^{-q}$ of $j$ lies between $1-h^{-q/2}$ and one. The corresponding two decreasing functions of $j/h$ sandwich the sum. Their integrals differ by a factor $(1-h^{-q/2})^{-q}=1+o(1)$ and the lower integral is
$I_{1-q}c(q)^{2+q}/B^{1+q}$. The missing initial intervals of both integrals contribute $o(1)$ by the same power bound. Their support ends before $J/h$, which diverges uniformly. This argument is uniform on compact positive $B$ intervals. For the minimum it suffices to restrict to such an interval. For example, the limit expressions at $B=1/16$ exceed two for every $q$, their price terms are decreasing, and the limit minima are one with $B\in[1/2,2/3]$. Homogeneity now proves~\eqref{eq:poweruniform}.

Scale all targets by $\gamma=(\log L)/\sqrt L$ and set $t=\log(1/\gamma)\sim(\log L)/2$. We claim that for every fixed $B>0$ the sum of the maximal prices tends to $1/(4B)$. Interpret the sum as an integral over $y=\log j$, so the quantity to integrate is $j s_j(B)$. Formally the maximal price is decreasing as a function of real $j\ge1$, and the difference between its sum and its integral up to $\sqrt m$ is at most twice its first value, $O(\gamma^2)$. The contribution to $j s_j$ from $q$ is
\begin{equation}\label{eq:peak}
 \frac{v^q}{4B}
  \big(\gamma c_m(q)- B v(1-e^{-qy})\big)_+^2,\qquad
               v=\exp(y-L/(2+q)).
\end{equation}
For $q\le q_0$ this is $O(\gamma^2(q_0+1/L))$. Indeed $v^q\le1$ for $v\le1$. For $v>1$ a positive term requires $1-e^{-qy}=o(1)$, so $v^q\le e^{qy}=O(1)$. These powers contribute $o(1)$ to the integral.

For $q\ge q_0$ the expression vanishes at $v\ge1$. The range $v<L^{-3/q_0}$ contributes $o(1)$ after integration, using $v^q\le L^{-3}$. On the remaining range put $q_y=L/y-2$. We have
\[
 y\ge L/3-3(\log L)/q_0,\qquad
 0\le q_y-q=O((\log L)/(Lq_0))=o(q_0).
\]
Here $e^{-qy}=o(1)$ uniformly. A positive term requires $v\le C_B\gamma$ for a fixed constant $C_B$. Thus~\eqref{eq:peak} is bounded above by
\[
       \frac{\gamma^2}{4B}\, O(q_y)e^{-t q_y},
\]
where on $q_y\le t^{-1/2}$ we can replace $O(q_y)$ by $(1+o(1))q_y$, by~\eqref{eq:poweruniform}. Since $|\dd y|=L\,\dd q_y/(2+q_y)^2$ in the decreasing direction, the integral is at most
\[
 (1+o(1))\frac{\gamma^2 L}{16B}
               \int_0^\infty q_y e^{-t q_y}\,\dd q_y+o(1)
        \ \longrightarrow\ \frac1{4B}.
\]

Conversely fix $0<l<u<\infty$. For $l/t\le q_y\le u/t$, choose $q$ by $L/(2+q)=y+t+2\log t$. Then $q=q_y+O(t/L)$ and $v=\gamma/t^2$. Throughout this interval $c_m(q)^2\sim q_y$, and~\eqref{eq:peak} is asymptotic to $\gamma^2q_y e^{-t q_y}/(4B)$. The integral over it tends to $(4B)^{-1}\int_l^u x e^{-x}\,\dd x$. Letting $l$ decrease to zero and $u$ increase without bound proves the claim.

The convergence of the price sum is uniform on compact positive $B$ intervals by monotonicity in $B$ and continuity of its limit. Its sum with $B$ has minimum tending to $\min_{B>0}(B+1/(4B))=1$ by the same compactness argument. Undoing the scaling by $\gamma$ proves the theorem.
\end{proof}

\section{Three candidates separate incentives from information}\label{sec:three}

The leading equivalence in Section~\ref{sec:tables} leaves open what happens with a small number of candidates. Consider unit range with three names. A ballot gives the favorite one and the last name zero. Only the value of the middle name is unknown. This makes it possible to compare exactly what the two restrictions cost.

\begin{theorem}\label{th:three}
With three candidates under unit range, the optimal distortions satisfy
\[
 D_{\rm ranks}=D_{\rm tables}=D_{\rm all}=10-6\sqrt2
 \ <\ \frac{19}{12}\ <\ D_{\rm SP}=\frac{19}{12-e_*/6}.
\]
The constant $e_*$ is the unique root in Theorem~\ref{th:exact}. Here ranks means the frequency of each candidate at each position. Tables adds all head-to-head counts. The other classes consist of all randomized ordinal rules and all strategyproof ordinal rules, respectively. The guarantee from ranks is optimal for each individual profile. For exactly eight voters the two optima are $3/2$ from rank counts or complete ballots and $19/12$ under strategyproofness.
\end{theorem}

Over all electorate sizes, the first value is about $1.51472$. The strategyproof value is $1.58333666269\ldots$, giving a welfare guarantee of approximately $0.631578$. Filos-Ratsikas and Miltersen~\cite{fm} obtained bounds of $0.616$ and $0.641$ on this welfare guarantee for large electorates. Our lower bounds on distortion use a common electorate size within each comparison. The upper bounds apply to every electorate size.

\subsection{The optimal lottery from the rank counts}

Let $f_i,s_i$ be the first- and second-place shares of name $i$ and put $t_i=f_i+s_i$. To guarantee a fraction $\rho$ of optimal welfare a lottery $q$ must satisfy
\begin{equation}\label{eq:three-primal}
 q\cdot f+q_i s_i\ \ge\ \rho\,t_i\qquad(i=1,2,3).
\end{equation}
Indeed the voter gives the middle name one exactly when it is $i$. These three tests also suffice. Against $i$, contributions from other middle names only help, and the remaining inequality is affine in the total middle utility for $i$. At its lower endpoint it follows from~\eqref{eq:three-primal} when $q_i\le\rho$, and from $q\cdot f\ge q_i f_i$ otherwise. Thus maximizing $\rho$ subject to the three tests and $q$ being a lottery solves the profile exactly.

To evaluate the guarantee over all profiles, weight the tests by a lottery $\lambda$ on the three comparisons. By finite minimax, feasibility is equivalent to
\[
 M:=\max_i(f_i+\lambda_i s_i)\ \ge\ \rho\,\lambda\cdot t
 \quad\text{for every }\lambda .
\]
Set $z=\sum_i s_i\lambda_i$. The mean of the three entries gives $M\ge(1+z)/3$. Taking their $\lambda$-weighted mean instead gives
\[
 \lambda\cdot t\le M+\sum_i s_i\lambda_i(1-\lambda_i)
               \le M+z(1-z).
\]
The last step uses $\sum_i s_i=1$. Hence the optimal distortion on any profile is at most
\[
 \max_{0\le z\le1}\left(1+\frac{3z(1-z)}{1+z}\right)
     =10-6\sqrt2 ,
\]
with maximum at $z=\sqrt2-1$.

For equality take $\lambda=(z,z,1-2z)$, $M=(1+z)/3$ and the following profile.
\[
\begin{array}{c|cccc}
 \text{Order}&ABC&BAC&CAB&CBA\\ \hline
 \text{Share}&(1-M)/2&(1-M)/2&M/2&M/2
\end{array}
\]
Here $s=(1/2,1/2,0)$ and all three entries in the definition of $M$ are equal. Both inequalities are tight. Taking rational shares tending to this profile proves sharpness for the supremum over finite electorates. Even the larger table has a simple interpretation in this case. The fraction ranking $A$ above $B$ minus $f_A$ gives the fraction reporting $CAB$. Relabeling recovers the entire distribution of orders.

\subsection{What truthfulness requires across profiles}

For fixed $n$, average any strategyproof rule over relabelings of voters and candidates as in Section~\ref{sec:sp}. Write $p_{ij}$ for the fraction ranking $i$ above $j$. The resulting lottery has the form
\begin{equation}\label{eq:three-form}
 q_i=\frac13+\alpha(f_i-1/3)+\sum_{j\ne i}g(p_{ij}-1/2),
 \qquad g(-x)=-g(x).
\end{equation}
This is the three-name form of the decomposition in Section~\ref{sec:sp}. A positional score is affine in $f_i$ and the expected number $2f_i+s_i$ of names below $i$, which equals $\sum_{j\ne i}p_{ij}$. A neutral choice from a uniform pair contributes an odd function of its centered support in addition to a constant. Normalizing the sum gives~\eqref{eq:three-form}. The coefficient and function can depend on $n$.

Here is a direct proof requiring only common prefixes and normalization. Use counts $(a,b,c,d,f,g)$ in the order $ABC,ACB,BAC,BCA,CAB,CBA$. Swapping adjacent names leaves every other candidate's probability unchanged, by testing common prefixes in both directions. Thus the probability of $A$ has the form $Q(a+b,c,f)$, symmetric in the last two arguments. Indeed its probability is independent of how first-place ballots for $A$ are split and likewise of the split of its last-place ballots. By neutrality and normalization,
\[
 Q(a+b,c,f)+Q(c+d,a,g)+Q(f+g,b,d)=1.
\]
Set $t=a+b$ and $d=n-t-c-f$. Compare $(0,t,c,d,f,0)$ with $(0,t,c,d,0,f)$. The probability of $C$ is unchanged. The change for $B$ is the same as when comparing $(0,0,0,c+d,t+f,0)$ with $(0,0,0,c+d,t,f)$, where again $C$ is unchanged. It follows that
\[
 Q(t,c,f)-Q(t,c,0)=Q(0,0,t+f)-Q(0,0,t).
\]
With $C$ always first, normalization gives $Q(0,0,j)+Q(0,0,n-j)=1-Q(n,0,0)$. Write $g_j=Q(0,0,j)-(1-Q(n,0,0))/2$. By the difference identity and symmetry, $Q(t,c,f)=B_t+g_{t+f}+g_{t+c}$ for some list $B$. The $g$ terms cancel on summing over the three names. Thus $B_i+B_j+B_k=1$ whenever $i+j+k=n$. Comparing $(i+1,0,n-i-1)$ and $(i,1,n-i-1)$ shows that all successive differences are equal. This yields~\eqref{eq:three-form} with $\alpha=n(B_1-B_0)$ and $g(j/n-1/2)=g_j$.

Compare welfare with $A$ in~\eqref{eq:three-primal}. The two rows below give the number of each order, the welfare vector in voter counts, and the resulting welfare divided by that of $A$.
\[
\begin{array}{c|c|c}
 \text{Profile}&\text{Welfare}&\text{Fraction obtained}\\ \hline
 (0,0,4,0,4,0)&(8,4,4)&2/3-\alpha/6\\
 (4,0,1,0,0,3)&(5,1,3)&3/5+3\alpha/20
\end{array}
\]
All pairs tie in the first row. In the second, $A$ and $B$ tie each other and both beat $C$ by the same margin. The pairwise adjustments cancel because $5+1=2\cdot3$. The two fractions move in opposite directions with $\alpha$ and coincide at $\alpha=4/19$, with common value $12/19$. This proves the stated separation without computation.

\lab{Exactly eight voters.} Both optima admit small finite certificates. On the first profile take $\lambda=(1/2,1/4,1/4)$, giving $\lambda\cdot t/M=3/2$. Conversely a lottery in multiples of $1/9$ always meets~\eqref{eq:three-primal} at $\rho=2/3$. For strategyproofness take $\alpha=4/19$ and $19g(x)=\min\{8x,5/2\}$ for $x\ge0$, extended by oddness. This meets the same tests at $\rho=12/19$. The program \texttt{three.py} checks both statements on all $\binom{13}{5}=1287$ profiles of eight voters, testing the 55 possible lotteries for the first statement and the specified rule for the second. This rule is strategyproof because a changed first-place report can only move the bonus away from the favorite, and a reversed comparison transfers probability toward the less preferred name.

\begin{corollary}[Exact randomization at eight voters]\label{co:tickets}
Suppose every outcome is drawn from $L$ equally likely tickets, with $L$ a fixed positive integer. For three candidates and eight voters under unit range, the optimum $3/2$ from rank counts is attainable exactly when $3\mid L$ and $L\ge9$. The same holds with complete rankings. The optimum $19/12$ under strategyproofness is attainable exactly when $38\mid L$.
\end{corollary}

\begin{proof}
On the first profile in the display above, the tests against $A$ and $B$ at fraction $2/3$ force $q_A=1/3$. Thus $3\mid L$. If $L=6$, consider $(3,0,1,1,1,2)$. The first and second counts are $(3,2,3)$ and $(2,5,1)$. With ticket counts $i,j,k$ the first-place contribution is $18-j$ in ticket units. The three tests require
\[
            2i-j\ge2,\qquad 4j\ge10,\qquad k\ge j-2.
\]
This gives $i+j+k\ge7$. Doubling the tickets excludes $L=3$ as well.

Conversely, for $L=9,12,15$, enumerate $i=0,\ldots,L$ and $j=0,\ldots,L-i$, setting $k=L-i-j$. For each of the 1287 count profiles, at least one triple passes the three tests. The program \texttt{tickets.py} performs this enumeration. The accompanying Lean proof verifies shorter lists of 25, 19 and 22 triples respectively. Selecting the first passing triple uses only rank counts. Two admissible ticket counts can be added by pooling the two allocations at every profile. Starting with these three sizes and adding nine proves sufficiency.

For strategyproofness the displayed clipped rule has probabilities in multiples of $1/38$. To see necessity even without anonymity or neutrality, average a putative optimum over relabelings. The two displayed profiles force $\alpha=4/19$ for the average. On the second profile its welfare is exactly $60/19$ against $A$. Every relabeling separately guarantees at least this much, so the original rule also gives equality. Hence
\[
          3+2(q_A-q_B)=5q_A+q_B+3q_C=60/19,
          \qquad q_A-q_B=3/38.
\]
This forces $38\mid L$ before averaging.
\end{proof}

Consequently neither optimum can be attained using a bounded number of independent fair bits. Any shorter draw could be padded to the common bound, making $L$ a power of two.

\subsection{An exact rule for a prescribed number of voters}\label{sec:lattice}

At eight voters the two binding profiles suffice. At nine the optimum changes, even though the two electorates differ by a single voter. We give a finite prescription for every size, and exact values for the first twenty-four.

\begin{proposition}\label{prop:finite-lp}
For three names under unit range and $n\ge1$, use variables $\alpha,\rho$ and $g_j=g(j/n-1/2)$, $0\le j\le n$. Eliminate $g_{n-j}=-g_j$, including $g_{n/2}=0$ when $n$ is even. Maximize $\rho$ subject to
\begin{align*}
 1-\alpha-6g_n&\ge0,\\
 g_{j+1}-g_j&\ge0,&\alpha+n(g_{j+1}-g_j)&\ge0
                  &&(0\le j<n)
\end{align*}
and the $A$ comparison in~\eqref{eq:three-primal}, using~\eqref{eq:three-form}, on every nonnegative integer six-tuple summing to $n$. The maximum is the optimal strategyproof welfare fraction $\rho_n$. A rational maximizing vertex always exists. Its coefficients in~\eqref{eq:three-form} give an optimal rule.
\end{proposition}

\begin{proof}
Symmetrize and use the representation above. A last-place candidate on a unanimous profile gives the first inequality. If $j$ other ballots rank $A$ above $B$, raising $A$ above $B$ at the bottom transfers $g_{j+1}-g_j$ to $A$. The same change at the top transfers $\alpha/n+g_{j+1}-g_j$. Both must be nonnegative. The bonus $\alpha$ itself need not be nonnegative.

Conversely these adjacent changes only transfer probability toward the raised candidate. From any report one can reach the true order by removing adjacent inversions, so no deviation helps. Oddness gives total probability one. To bound any candidate's probability below, start with every voter ranking this name last, then raise it ballot by ballot, keeping the relative orders of the others fixed. The starting probability is $(1-\alpha)/3-2g_n$. The $A$ tests suffice by relabeling and the three welfare tests. Finally, summing the swap inequalities gives $0\le g_n$ and $-2g_n\le\alpha$, so the first inequality bounds all the coefficients. Restricting $0\le\rho\le1$ is harmless since the uniform lottery is feasible at zero. The resulting polytope is nonempty, bounded and rational. Maximizing and selecting, for instance, the lexicographically least maximizing vertex gives a finite prescription.
\end{proof}

\begin{center}
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr}
\toprule
$n$ & $\rho_n$ & $n$ & $\rho_n$ & $n$ & $\rho_n$\\
\midrule
1 & 1 & 9 & $643/1004$ & 17 & $4300/6783$ \\
2 & $2/3$ & 10 & $567/893$ & 18 & $8167/12903$ \\
3 & $2/3$ & 11 & $1532/2411$ & 19 & $238101/376231$ \\
4 & $2/3$ & 12 & $40/63$ & 20 & $498/787$ \\
5 & $11/17$ & 13 & $4694/7403$ & 21 & $508/803$ \\
6 & $23/36$ & 14 & $475/751$ & 22 & $2268/3589$ \\
7 & $11/17$ & 15 & $37757/59445$ & 23 & $214431/338669$ \\
8 & $12/19$ & 16 & $12/19$ & 24 & $12/19$ \\
\bottomrule
\end{tabular}
\end{center}

For each entry, \texttt{finite.json} supplies a feasible rational vertex candidate and nonnegative row multipliers. The checker \texttt{finite.py} multiplies each welfare comparison by $3n^2$ when using shares. It tests the candidate and checks that the weighted sum of constraints is the displayed number minus $\rho$. Neither optimality nor the exact values depend on floating-point tolerances. In particular $\rho_n$ need not be monotone in $n$. There is an order under replication. For every positive integer $k$, $\rho_{kn}\le\rho_n$ because the larger grid restricts to the smaller one, and each smaller upper-swap inequality follows by summing $k$ adjacent increments in the larger grid.

\subsection{How close is the eight-voter bound?}\label{sec:three-certificate}

Five profiles make the inequality strict. In the following array the last column gives a positive multiplier.
\[
\begin{array}{rrrrrr|r}
 ABC&ACB&BAC&BCA&CAB&CBA&\text{Multiplier}\\ \hline
 0&0&768&0&768&0&43885615875\\
 768&0&193&0&0&575&76464193536\\
 632&0&294&0&0&610&420446208\\
 782&0&122&57&0&575&807665664\\
 754&0&207&0&0&575&776601600
\end{array}
\]
Multiply the $A$ inequalities in~\eqref{eq:three-primal} by these numbers and add. Substitution of~\eqref{eq:three-form} cancels $\alpha$ and every value of $g$. Dividing the resulting comparison welfare by the constant term gives
\[
 D_{\rm SP}\ge \frac{278820650505}{176097230086}
 =\frac{19}{12}+\frac{217213}{1056583380516}.
\]

What causes this small gap? A first-place bonus and a single pairwise margin suffice to balance the two eight-voter profiles. At finer resolutions the comparison against $A$ puts an upper bound on the adjustment for one margin in terms of the adjustments at others. The five profiles above form a finite chain of such constraints. Appendix~\ref{sec:exact} follows two families of constraints to their fixed point and proves the corresponding rule feasible. It gives the sharp value, allowing different rules for different electorate sizes. A direct rational implementation comes within $10^{-8}$ of it.

\section{Unrestricted rules under other normalizations}\label{sec:fullnorm}

The information bound used all rival experiments to force a single lottery from a single pair of tables. With the links on each ballot restored the rule can distinguish those experiments. We now determine the optimal unrestricted cost for symmetric norms, under a condition satisfied by every fixed norm and uniformly over all power norms.

An equal split among $j$ names gives each $1/a_{\ell j}$, with total utility $j/a_{\ell j}$. Its reciprocal $a_{\ell j}/j$ is nonincreasing in $j$, by averaging the $j$-subsets of a larger set and applying convexity. Put
\[
 L_-=\left\lfloor\frac{\sqrt m}{(\log m)^3}\right\rfloor,\qquad
 L_+=\left\lceil\sqrt m\,(\log m)^3\right\rceil,\qquad
 \alpha_\ell=a_{\ell,L_+}/L_+.
\]
Use these definitions for sufficiently large $m$. Assume
\begin{equation}\label{eq:stable}
          \max_\ell (a_{\ell,L_-}/L_--\alpha_\ell)=o(1).
\end{equation}
For a fixed finite collection of norms consistent under adjoining zeros, both terms converge to the same limit. For power norms they are $L_\pm^{-q}$, $q=1-1/p$. Their difference is at most $\log(L_+/L_-)/(e\log L_-)$ by differentiation in $\log L_\pm$. Thus even a changing collection of powers is covered.

\subsection{A formula using the first-place shares}

Rescale the targets to $\max_\ell d_\ell=1$. For $0\le\rho\le1$ define
\[
 b_\ell(\rho)=1-\rho+\rho/\alpha_\ell .
\]
For $s=1,2$, let
\[
 F_s(\rho)=\max_{x_j\ge0,\,\sum x_j\le1}
 \sum_{j=s}^m x_j\max_\ell
       \frac{g_{\ell j}}{b_\ell(\rho)}(d_\ell-X_j)_+,
 \qquad X_j=\sum_{i=s}^j x_i .
\]
Starting at position two leaves the first place free for a filler name. Put
\[
                    W_m=\max_{0\le\rho\le1}
          \{\rho F_1(\rho)+(1-\rho)F_2(\rho)\}.
\]
\begin{theorem}[Unrestricted frontier]\label{th:fullnorm}
Under~\eqref{eq:stable}, the infimum of $\max_\ell d_\ell D_m(f,\ell)$ over all rules receiving complete rankings is
\[
                        (2\sqrt{W_m}+o(1))\sqrt m .
\]
The lower bound needs only constant utility on a proper prefix and zero elsewhere.
\end{theorem}

For just one norm let $C_s$ be the list value starting at rank $s$ with caps $g_j$ and target one, before division by $b(\rho)$. The objective for $W_m$ is a ratio of affine functions of $\rho$, so
\begin{equation}\label{eq:twoends}
                             W_m=\max\{\alpha C_1,C_2\}.
\end{equation}
At fixed finite $p>1$ only $C_2$ survives asymptotically. At $p=1$ we recover $C_1$. The change occurs in a narrow interval of powers. If $(1-1/p)\log m\to z\in[0,\infty)$, then
\begin{equation}\label{eq:change}
 W_m\longrightarrow\max\{e^{-z/2}C,\ 1-1/(4C)\}.
\end{equation}
Indeed the first finitely many caps converge to reciprocal ranks, the uniform truncation estimate below applies, and~\eqref{eq:back} at rank one gives the second value. For example a power slightly above one can have a smaller optimal distortion than either standard normalization. For any fixed $p>1$, $C_2$ can be computed by the recursion starting at rank two.

\lab{Truncating the lists.}
Retaining just $r$ consecutive positions beginning at $s$ changes $F_s$ by at most $1/r$. Round every cumulative sum $X_j$ to $\lfloor r X_j+U\rfloor/r$ with the same uniform $U\in[0,1)$. The increments remain nonnegative, sum to at most one, and have their original expectations. Each coefficient of an increment in the objective changes by at most $1/r$ by Lipschitz continuity. After rounding there are at most $r$ nonzero steps. Moving them forward without gaps only increases their rewards, by monotonicity of the caps.

\subsection{The unrestricted upper bound}

Call a name frequent if its first-place share exceeds $1/(\sqrt m\log m)$. Let $\rho$ be the fraction of ballots with a frequent favorite. Start with weight one on each name and add $L_-$ to every frequent name. The total weight is $m+o(m)$. In domain $\ell$ the utility of this weight vector on any ballot is at least one. On a ballot with a frequent favorite it is at least $1/\beta_\ell$, where $\beta_\ell=a_{\ell,L_-}/L_-$. Indeed write $u$ as the sum of prefix indicators times the successive utility gaps. Since $a_{\ell j}\le a_{\ell,L_-}+\beta_\ell j$, the triangle inequality gives
\[
               1\le \beta_\ell (L_- u_{\rm top}+\sum_a u_a).
\]
The mean utility of the weight vector is thus at least $\widetilde b_\ell=1-\rho+\rho/\beta_\ell$.

Replace $b$ by $\widetilde b$ in the list values and let $V=\rho\widetilde F_1+(1-\rho)\widetilde F_2$. Then $V\le W_m+o(1)$ uniformly over profiles. Along subsequences with $\rho$ bounded below this follows from~\eqref{eq:stable}, since $x/(x(1-\rho)+\rho)$ is Lipschitz with constant at most $1/\rho$. When $\rho\to0$ the first term is $o(1)$ and the second is at most $F_2(0)$.

Apply the proof of Lemma~\ref{lm:lot} with caps $g_{\ell j}/\widetilde b_\ell$, omitting the first term on ballots whose favorite is infrequent. The average of the one-ballot bounds is at most $V$, since on those ballots we may start the list at position two. The omitted contribution to any individual divided shortfall is at most $1/(\sqrt m\log m)$. Thus for any $\lambda>0$ there is a measure of mass $\lambda$ whose mean shortfall against each rival in domain $\ell$ is at most
\[
               \widetilde b_\ell
                 \left(V/\lambda+1/(\sqrt m\log m)\right).
\]
Buying the weight vector above with the coefficient in parentheses covers every constraint. Taking $\lambda=\sqrt{mV}$ gives the upper bound, with the limiting choice if $V=0$. The corresponding linear program can minimize total mass directly.

\subsection{A matching profile}

Fix a large truncation length $r$. Take rational $\rho$ approaching the maximum for the truncated lists to within $o(1)$ in value, using continuity for each $m$. Write $\pi_1=\rho$, $\pi_2=1-\rho$. Choose optimal lists $x_{sj}$ and maximizing domains $\ell_{sj}$ for each position. Discard zero steps and empty ballot types. We can suppose all retained rewards are positive and all positive steps consecutive from the starting rank. Set
\[
  h_{sj}=g_{\ell_{sj},j}/b_{\ell_{sj}}(\rho),\quad
  D_{si}=\sum_{j\ge i} x_{sj}h_{sj},\quad
  V=\sum_s\pi_s\sum_j x_{sj}h_{sj}(d_{\ell_{sj}}-X_{sj}).
\]
Here $X_{sj}$ is the cumulative sum of that list. The value $V$ is bounded away from zero because at $\rho=0$ one step at position two in the domain with target one gives at least $1/8$. Rescaling each list in both directions as in Lemma~\ref{lm:groups} gives
\begin{equation}\label{eq:fullident}
 \sum_{s,j}\pi_s x_{sj}h_{sj}d_{\ell_{sj}}=2V,\qquad
 \sum_{s,i}\pi_s x_{si} D_{si}=V.
\end{equation}

Put $\sigma=\sqrt{m/V}$. Give each $(s,i)$ a separate group of
\[
             k_{si}=\left\lceil\sigma\pi_s D_{si}
                                +\sqrt m/\log m\right\rceil
\]
candidates. There are $O_r(\sqrt m)$ group members in total and the remaining names are fillers. On fraction $\pi_s$ of the ballots place one uniform member of each group of type $s$ at its prescribed rank, independently. On type two ballots rank a random filler first. Complete the first $L_+$ positions with uniformly shuffled fillers, and the rest arbitrarily. Use exact finite frequencies.

For each member $a$ of group $(s,j)$ make a comparison in domain $\ell=\ell_{sj}$ with weight $x_{sj}/b_\ell(\rho)$. Voters displaying $a$ at $j$ in type $s$ give its prefix height $g_{\ell j}$. All other voters of type one give their first $L_+$ names height $1/a_{\ell,L_+}$, while all other voters of type two give just their favorite value one. Utilities outside each indicated prefix are zero. The weighted sum of targets is at least $2V$ by~\eqref{eq:fullident}.

Consider the contribution of the short prefixes ending at the indicated group members. Any member of group $(s,i)$ receives at most $\pi_s D_{si}/k_{si}\le1/\sigma$ from all such comparisons, by independence at later positions. Their combined contribution to all fillers is $O_r(1)$ since at most one filler precedes a displayed rival, and it is spread uniformly.

For the remaining contributions put $M=\sum_{s,j}k_{sj}x_{sj}=\sigma V+o_r(\sqrt m)$, where the little-oh is as $m\to\infty$ at fixed $r$. The total across all candidates is at most $M$ since the corresponding average total utility is bounded by $b_\ell(\rho)$ before weighting. Filler symmetry therefore bounds the total per filler, including the short prefixes, by
\[
                     \frac{M+O_r(1)}{m-O_r(\sqrt m)}
                       =1/\sigma+o_r(1/\sqrt m).
\]
Only the long type one prefix can contribute to an active name in this remaining calculation. Its contribution to a member of group $(1,i)$ is at most $M/(L_+ k_{1i})=o_r(1/\sqrt m)$, since $\rho/(b_\ell(\rho)a_{\ell,L_+})\le1/L_+$. Thus every lottery has weighted welfare at most $1/\sigma+o_r(1/\sqrt m)$. Dividing the weighted targets by this bound and finally letting $r$ increase proves Theorem~\ref{th:fullnorm}.

\subsection{The cost of an unknown power with complete ballots}\label{sec:fullprice}

The factor in Theorem~\ref{th:unknown} diverges for truthful rules and for rules operating on the two tables. Under complete rankings without incentives the corresponding factor is small, but strictly above one.

\begin{theorem}[Unrestricted cost of an unknown power]\label{th:fullprice}
Let $D^\circ_m(p)$ be the optimal unrestricted distortion when the power is known. Put
\[
 D=1-1/(4C),\quad A=D/C,\qquad
 a=1/(2\sqrt C),\quad b=1/(2\sqrt D),\qquad
 x=\frac{a-2ADb}{2(1-AD)} .
\]
Then over all randomized rules receiving complete rankings,
\begin{equation}\label{eq:all-p}
 \lim_{m\to\infty}\inf_f\sup_{1\le p\le\infty}
             \frac{D_m(f,p)}{D^\circ_m(p)}
       = 2\sqrt{x(a-x)+AD(b-x)^2}=1.03710577\ldots .
\end{equation}
The lower bound already holds if the power can only be one or a number $p_m$ satisfying $(1-1/p_m)\log m\to -2\log A$.
\end{theorem}

The sequence $p_m$ is important. The worst pair of conventions becomes arbitrarily close in exponent. Even for such nearby powers the total utility of a long, flat prefix can differ by a factor bounded away from one.

\begin{proof}
Write $\beta=1/p$. For the caps $j^{-\beta}$ let $C_{s,m}(\beta)$ denote the single-domain list value from rank $s$, and let $C_s(\beta)$ be its limit. The convergence is uniform and the limits continuous by the truncation estimate. For all powers simultaneously use targets
\[
             d_{\beta,m}=\frac{1}{2\sqrt{\max\{
             \alpha_{\beta} C_{1,m}(\beta), C_{2,m}(\beta)\}}}.
\]
By~\eqref{eq:twoends} these are uniformly asymptotic to $\sqrt m/D^\circ_m(p)$. The formulas for unnormalized targets follow by homogeneity. The targets are bounded by $b+o(1)$ since $C_{2,m}(\beta)\ge C_{2,m}(1)$. Theorem~\ref{th:fullnorm} holds for this compact family as well. The list maxima are attained by continuity. For the upper bound, all the constraints are closed in the compact set of measures of the specified mass and every finite subset is feasible. The lower bound uses finitely many domains for any fixed truncation.

Take subsequences along which $\rho$ converges. The following envelope bounds can first be used at each of finitely many ranks and then passed to the full lists by truncation. When $\rho\to0$ only the list starting at rank two contributes in the limit. Its value is at most
\begin{equation}\label{eq:lowtest}
 \sup_{x_j\ge0}\sum_{j\ge2} x_j
      \max_{0\le\beta\le1}j^{-\beta}
       \left(\frac1{2\sqrt{C_2(\beta)}}-X_j\right)_+ < .2688 .
\end{equation}
We give the finite rational checks for this inequality and two more bounds below. Suprema over lists here can be taken over finite lists, stopping before any cumulative sum exceeds $b$.

Suppose $\rho$ tends to a positive limit, also denoted by $\rho$. Any sequence of powers giving a positive limiting coefficient must have $\alpha_{\beta}$ bounded away from zero. Thus $\beta\to1$, and the caps at fixed positions tend to reciprocal ranks. The possible limiting values $u$ of $\alpha_\beta$ range up to one. For $u\le A$ the limiting target equals $b$ so $u=A$ dominates all smaller values. The limiting coefficient at rank $j$ is bounded by $H_\rho(y)/j$ at cumulative mass $y$, where
\[
       H_\rho(y)=\max_{A\le u\le1}
       \frac{(a\sqrt u-uy)_+}{\rho+(1-\rho)u}.
\]
For a function $H$ write $V_s(H)=\sup_x\sum_{j\ge s} x_j H(X_j)/j$. Put $Q(y)=A(b-y)_+$. Then
\[
 [\rho+(1-\rho)A] H_\rho(y)\le
                  \rho H_1(y)+(1-\rho)Q(y).
\]
Indeed write $q_u=(a\sqrt u-uy)_+$. When $q_u>0$,
$Q/q_u\ge\sqrt{A/u}\ge1-(u-A)$ since $2A>1$. The ratio of the two affine denominators in the claim is at most $1-(1-\rho)(u-A)$. Multiplication gives the bound.

We have $V_1(Q)=1/4$, $V_2(Q)=A/4$. Write $E_s=V_s(H_1)-V_s(Q)$. We will show
\begin{equation}\label{eq:highchecks}
 V_1(H_1)=x(a-x)+AD(b-x)^2>.26889,\qquad V_2(H_1)<.155 .
\end{equation}
In particular $E_2<(1+A)E_1$. By convexity of $V_s$ in its argument the limiting list value is bounded by
\[
 \frac14+\frac{\rho^2 E_1+\rho(1-\rho)E_2}{\rho+(1-\rho)A}
 \ \le\ \frac14+E_1.
\]
Equality is possible at $\rho=1$ using only $u=1,A$, as the next calculation shows.

\lab{The critical list.}
Maximizing the quadratic in $\sqrt u$ gives
\[
 H_1(y)=\begin{cases}
      a-y&0\le y\le a/2,\\
      a^2/(4y)& a/2\le y\le b/2,\\
      A(b-y)_+& y\ge b/2.
 \end{cases}
\]
Among lists starting at one with $X_1<a/2$ and $X_2>b/2$, the reward is at most
$X_1(a-X_1)+AD(b-X_1)^2$. The maximum occurs at the stated $x$. It is achievable in the limit by taking this first step and using the optimal reciprocal-rank list from rank two with residual $b-x$. Indeed $x<a/2$ and the second cumulative sum $x+(1-4D)(b-x)$ exceeds $b/2$ by~\eqref{eq:back}. Only the first step uses $u=1$ and every later step uses $u=A$. This proves the lower bound with the two powers stated in the theorem.

\lab{The finite bounds.}
The calculation in \texttt{all\_powers.py} uses integer arithmetic. We describe the recurrence and error estimates so the bounds can be checked without optimizing a continuous function. With a mesh $1/Q_0$ round all cumulative sums as in the truncation argument. They remain at most $5/4$. All the reward coefficients are one-Lipschitz and total increments are at most $5/4$. The maximum on the grid plus $5/(4Q_0)$ therefore bounds the continuous supremum. If $f_j(k)$ bounds the coefficient at $k/Q_0$, the backward step is
\[
      U_j(i)=\max_{i\le k\le5Q_0/4}
       \left\{\frac{k-i}{Q_0}f_j(k)+ U_{j+1}(k)\right\}.
\]
The program computes this maximum as the upper envelope of lines, inserting $k$ in decreasing order.

For $H_1$ take $Q_0=8192$, $f_j(k)=H_1(k/Q_0)/j$ rounded up. From position 16 onward use the upper bound $(b-y)_+^2/32$ at $y=X_{15}$, obtained by integrating $(b-y)_+/16$. This bound is convex, so rounding its argument in expectation cannot reduce it. The following upper bounds include the grid error.
\begin{center}
\begin{tabular}{lc}
\toprule
Lists tested & Upper bound\\
\midrule
Starting at one, $X_2\le b/2$ & $.2687$\\
Starting at one, $X_1\ge a/2$ & $.2650$\\
Starting at two & $.1550$\\
\bottomrule
\end{tabular}
\end{center}
Use the ceiling of $Q_0 b/2$ for the first restriction and the floor of $Q_0 a/2$ for the second. These bounds establish~\eqref{eq:highchecks}.

For~\eqref{eq:lowtest} take $Q_0=1024$. After rounding at most 1,280 positive increments remain. Shift them to ranks 2 through 1,281. Split $[0,1]$ into 512 equal intervals. On each, take the rank cap at the left endpoint and bound the target from above using $C_{2,1281}$ at the right endpoint. Both choices increase the coefficient. Compute these constants by~\eqref{eq:back}, rounding caps and continuation values down for the latter bound. Repeated square roots give intervals for the powers. Taking the largest coefficient over all intervals at each grid point gives an upper bound below $.2688$ by the same recurrence. This finishes the proof.
\end{proof}

\section{A formula without a stability condition}\label{sec:allnorm}
The first-place formula in Theorem~\ref{th:fullnorm} uses a scale on which a long flat prefix has almost the same total utility whether it ends just before or just after rank $\sqrt m$. There are natural exceptions. For instance, normalize by the sum of the largest $\lfloor\sqrt m\rfloor$ utilities. Then $a_j=\min(j,\lfloor\sqrt m\rfloor)$, and the two ratios in~\eqref{eq:stable} tend to one and zero. We now give a formula that also covers such cases.

The same calculation permits different voters to use different conventions. In scenario $\ell$, each voter can be normalized by \emph{any} norm in a given collection $\mathcal N_\ell$. Choices are independent across voters in the sense of being unrestricted, with no distributional assumption. A singleton collection recovers one common normalization. An unknown common power corresponds to many singleton scenarios. An electorate in which each voter may use her own power corresponds to just one scenario. The rule knows the collections and targets, but sees only rankings.

For each scenario define
\[
   g_{\ell j}=\max_{N\in\mathcal N_\ell}1/N(\one_{[j]}),
   \qquad a_{\ell j}=\max_{N\in\mathcal N_\ell}N(\one_{[j]}),
   \qquad [j]=\{1,\ldots,j\}.
\]
Thus $g_{\ell j}$ is the highest feasible rank utility and $1/a_{\ell j}$ is the lowest feasible height of a uniform prefix. They need no longer agree. We take closures of the finitely many numerical parameters if necessary, since the tests below use only limits of prefix utilities. The characterization of the three restricted classes in Theorem~\ref{th:tables} requires no new formula. In~\eqref{eq:prices} maximize over all individual norms, each with the target of its scenario and its own pair of parameters. The score inequality there holds separately on each ballot, and the matching experiments can each use a single convention.

\subsection{The unrestricted optimization}
Write $H=\sqrt m$ and $R=\lfloor m^{1/8}\rfloor$, and normalize the largest target to one. A list consists of nonnegative steps $x_j$ at ranks $j\le m$, at most $R$ positive, with $X_j=\sum_{i\le j}x_i\le1$. For each positive step choose a scenario $\ell_j$. Also choose a length $s_\ell\in\{1,\ldots,m-1\}$ for each scenario. The list, the assignments and these lengths form one type. Take a distribution $\pi$ on types and put
\begin{align}
 V_\ell(t)&=\E_\pi\sum_{j:\ell_j=\ell}
          x_j g_{\ell j}(d_\ell-X_j-tj/H)_+,\nonumber\\
 B_\ell(t)&=\E_\pi\frac{t s_\ell+H X_{s_\ell}}{a_{\ell,s_\ell}}
                    =t b_\ell+E_\ell.\label{eq:generalB}
\end{align}
The term $t j/H$ prices the names preceding a rival as well as the rival itself. The denominator accounts for the cost of satisfying that scenario on the other ballots. In particular, an unmarked first rank permits $s_\ell=1$ and $B_\ell=t$.

\begin{theorem}[Arbitrary symmetric normalizations]\label{th:anynorm}
Allow any family of scenarios as above, changing with $m$. Set
\begin{equation}\label{eq:anynorm}
  U_m=\sup_\pi\inf_{t>0}
      \left\{t+\sum_\ell V_\ell(t)/B_\ell(t)\right\},
\end{equation}
using at most $R$ scenarios and at most $4R+1$ types. With complete rankings the optimal cost is $(U_m+o(1))\sqrt m$, uniformly in the family. All lower bounds use only utilities constant on proper prefixes. For one scenario one can equivalently use
\begin{equation}\label{eq:singlenorm}
  U_m=\inf_{t>0}\left\{t+
       \max_x\frac{\sum_j x_j g_j(1-X_j-tj/H)_+}
                       {\min_{s<m}(t s+H X_s)/a_s}\right\}.
\end{equation}
The exponent $1/8$ merely bounds the size of the optimization. Any fixed exponent strictly between zero and $1/4$ works in its place.
\end{theorem}

For example when every voter may choose her own power, $g_j=1$ and $a_j=j$. The fraction in~\eqref{eq:singlenorm} is at most $1/(2t)$ by~\eqref{eq:flat}. Equal small steps starting at rank two with $s=1$ attain the bound in the limit for $t$ in compact subsets of $(0,\infty)$. Thus the sharp distortion is $\sqrt{2m}(1+o(1))$. Here the leading constant is already forced by a common maximum norm. For the restricted classes the worst price at a rank is determined by one of the two endpoints. In fact as a function of the prefix norm $a\in[1,j]$ the price is proportional to $(d-B(j-a)/m)_+^2/a$, which is convex as the supremum of the affine expressions in~\eqref{eq:price-dual}.

\subsection{How to use the scalar minimization}
For a distribution $\pi$ of the lists alone write
\[
       \mathcal B_\ell(t)=\E_\pi\min_{s<m}
                                  (t s+H X_s)/a_{\ell s}.
\]
For a finite family define
\begin{equation}\label{eq:pricedlists}
 J_\pi(t)=t+\E_\pi\sum_j x_j\max_\ell
          \frac{g_{\ell j}(d_\ell-X_j-tj/H)_+}{\mathcal B_\ell(t)}.
\end{equation}
Every denominator is increasing, concave and at least $t$. Thus $J_\pi$ is convex, since on $t>0$ each quotient is the maximum over choices of the lengths of a positive part of a decreasing affine function divided by a positive increasing affine function. Here the length choices for a denominator may vary by list. For distributions of finite support the maximum involves finitely many branches.

For any such $\pi$ with at most $R$ steps per list and a family of size at most $R$,
\begin{equation}\label{eq:finitebranch}
                  \inf_{t>0}J_\pi(t)\le U_m .
\end{equation}
Minimize first over $t\ge\delta$ for any $\delta>0$. At a minimizer choose maximizing scenarios for the steps and minimizing lengths for the denominators. By mixing ties one can preserve a zero subgradient at an interior minimizer or a nonnegative right derivative at $\delta$. More explicitly, on the left choose maximizing scenarios and lengths giving the left derivative and on the right those giving the right derivative. The lengths in each denominator affect every numerator for that scenario in the same direction. The two resulting choices have identical denominators at the minimum. Interpolate the distributions of step assignments and of lengths separately conditional on the lists. The resulting derivative varies continuously between the two extremes, with the appropriate one-sided choice for any hinge at zero. Thus the expression in~\eqref{eq:anynorm} has the same constrained minimum. One can retain just $4R+1$ types by the convex hull theorem in dimension $4R$, preserving for each scenario $b_\ell,E_\ell,V_\ell$ and the selected slope of $V_\ell$ at that point. These are expectations of quantities on individual types. The unconstrained minimum is smaller by at most $\delta$, since the sum of the fractions is nonincreasing. Let $\delta$ tend to zero.

For one scenario the maximum of a ratio of two averages is bounded above by the maximum of the individual ratios. For the reverse inequality in~\eqref{eq:singlenorm}, minimize the displayed maximum over $t\ge\delta$ and use at most two active lists with lengths, whose derivatives bracket zero at an interior minimum. The lists exist by compactness. To see the derivative assertion take maximizing lists at nearby arguments and pass to a limit, using the two affine branches of each positive part. Choose their mixing probabilities inversely proportional to the denominators times the desired derivative weights, so the derivative of the ratio of averages is the required weighted average of derivatives. At the endpoint choose a branch with nonnegative right derivative. Again the loss on removing $\delta$ is at most $\delta$.

\subsection{A matching profile for the general formula}
First fix a finite family of at most $R$ scenarios with maximum target one and maximize~\eqref{eq:anynorm} over its types. A maximum exists by upper semicontinuity on the compact parameter set. The value lies between $1/\sqrt2-o(1)$ and two, by a single step of size $1/2$ at rank two with length one and by testing $t=1$. These bounds hold also for a subfamily whose highest target tends to one. For the unrestricted supremum we may take families with cost bounded below by a fixed positive constant.

Take an optimizing distribution. Use $t$ for a minimizing argument, at first allowing the right limit at zero. For a term whose hinge is strictly positive keep its affine argument. For one that is strictly negative use zero. At equality use a fraction of the affine argument so the first derivative in $t$ vanishes, or is nonnegative at zero. These choices give a smooth lower bound tight at the minimum, convex in $t$ because a retained numerator has nonnegative intercept and nonpositive slope. At zero only terms with positive value need be retained. Such a term has $E_\ell>0$ there by finiteness.

The minimum cannot be at zero. Scale all steps down together. For the retained smooth expression at zero each nonzero quotient of the form $(uP-u^2 Q)/(u E)$ has strictly negative derivative in the scale $u$ at one, since $Q>0$. This would improve the minimized value. To justify differentiating that minimum, the retained expression is strictly convex in $t$ near its minimizer and has a unique minimum, since at least one quotient is positive. The minimizing arguments remain in a compact interval locally and converge to this minimum under perturbation. Comparing at the old and new minimizers gives the asserted derivative, also at the endpoint. If all numerator values vanished at a positive minimizer, the left derivative could vanish only with some hinge retained at equality. The same derivative argument below excludes this case.

At $t>0$ the same smooth comparison gives the ordinary first-order conditions in the steps of each type with positive mass. In this use of the comparison a retained hinge with zero value has strictly positive intercept, hence still gives strict convexity. Some term must be retained since the linear term $t$ has slope one. Write
\[
 z_\ell=V_\ell/B_\ell^2,\qquad
 h_j=g_{\ell_j j}/B_{\ell_j},\qquad
 D_i=\sum_{j\ge i}x_j h_j
\]
within one type, evaluating all quantities at the minimum. Here and in the derivative calculations multiply $h_j$ by the retained fraction at a tie, and take it to be zero at a discarded step. The derivative with respect to a positive step $x_i$, divided by its type probability, is
\begin{equation}\label{eq:stepder}
 h_i(d_{\ell_i}-X_i-ti/H)
        -D_i-H\sum_{\ell:s_\ell\ge i}z_\ell/a_{\ell,s_\ell}.
\end{equation}
It must be zero. Indeed decreasing any positive step is feasible, so this derivative is nonnegative. If the sum of the steps is one the last positive step is discarded and has derivative at most zero, hence zero. Transferring from that last step to any earlier positive step proves the opposite inequality. At a hinge with value zero a positive retained fraction would now give strictly negative derivative, impossible. In particular there is a strictly positive reward. All retained terms have their full coefficient, and
$d_{\ell_i}-X_i-ti/H\ge x_i$ on such steps.

The two identities needed below follow from differentiating in $t$ and scaling all steps:
\[
  1=\sum_\ell z_\ell b_\ell+\E_\pi\sum_i x_i h_i i/H,\qquad
  Q:=\E_\pi\sum_i x_i h_i X_i=t\sum_\ell z_\ell b_\ell\le t.
\]
For the second identity, multiply~\eqref{eq:stepder} by $x_i$ and sum, using $\sum V_\ell/B_\ell=\sum z_\ell(t b_\ell+E_\ell)$. The minimizing $t$ stays bounded below. Indeed the terms with $X_i\le v$ contribute at most $\sqrt v$ to $\sum V_\ell/B_\ell$ by Cauchy--Schwarz and $\sum z_\ell\le1$. The others contribute at most $Q/v$. A fixed positive lower bound on the objective gives the claim by taking $v$ sufficiently small.

For each retained step of each type of probability $\pi_s$ form a separate group. Its ideal size and actual size are
\[
 k_i^*=H\pi_s h_i(d_{\ell_i}-X_i-ti/H),\qquad
 k_i=\lceil k_i^*\rceil .
\]
Use one uniformly random member at rank $i$ on ballots of that type, independently across the positions. The total number of group members $M$ is $O(RH+R^2)=o(m)$. Other names are fillers. Put all unshown group members last and permute the fillers uniformly on the free positions. This is possible because each retained rank is at most $H/t$. The distributions of types can be approximated arbitrarily closely by rational ones at the end, with groups fixed.

For each member of a group at $i$ weight its comparison in scenario $\ell_i$ by $x_i k_i^*/(B_{\ell_i} k_i)$. The total comparison weight in scenario $\ell$ is exactly $H z_\ell$. On a ballot displaying the member in its assigned slot give the prefix through $i$ height $g_{\ell_i i}$. On all other ballots use the length $s_\ell$ of that ballot's type at height $1/a_{\ell,s_\ell}$, shortening to $m-M$ and using the corresponding height if necessary. Shortening increases height by at most a factor $1+o(1)$ since $a_{\ell j}/j$ is nonincreasing. Every prefix is proper. The two height choices may use different allowed norms.

The weighted sum of targets is at least
\[
      \E_\pi\sum_i x_i h_i d_{\ell_i}-O(R^2/H)
       = t+\sum_\ell V_\ell/B_\ell-o(1).
\]
Rounding a group size costs at most $\pi_s x_i h_i/k_i^*\le1/H$ in this sum. The equality uses both derivative identities. A member at position $i$ receives weighted welfare from displayed and remaining comparisons together at most
\[
     (1+o(1))\frac{\pi_s}{k_i}
        \left[D_i+H\sum_{\ell:s_\ell\ge i}z_\ell/a_{\ell,s_\ell}\right]
                  \le (1+o(1))/H
\]
by~\eqref{eq:stepder}. Indeed a displayed comparison at a later position has uniform incidence at position $i$, and at $i$ itself only the member's own comparison contributes. The total over all candidates is at most
\[
       \E_\pi\sum_i x_i h_i i+H\sum_\ell z_\ell b_\ell=H.
\]
Here shortening cannot increase the total utility of a prefix. By symmetry the same bound $(1+o(1))/H$ holds per filler. The weighted comparison proves the lower bound, uniformly for all choices of the family.

\subsection{Reducing the number of scenarios}\label{sec:reduce-scenarios}
For the upper bound it suffices to control~\eqref{eq:pricedlists} when $\pi$ is supported on lists whose steps are multiples of $1/r$ for a fixed integer $r$. We claim that for every fixed $0<\eta<1/10$, uniformly over these distributions of finite support and all finite families,
\begin{equation}\label{eq:allbranches}
             \min_{\eta\le t\le3} J_\pi(t)\le U_m+2\eta
\end{equation}
for sufficiently large $m$ depending only on $r,\eta$.

Here is why so few scenarios suffice. On $t\in[\eta,3]$ approximate all targets and all $g_{\ell j}$ with a fixed small additive error $\epsilon$, and the minimizing denominators for each possible list within a factor $1+O(\epsilon)$. One can choose a single set of at most $(1+\log m)^{C_{r,\eta,\epsilon}}$ representative scenarios to do this. Indeed record the caps at ranks $1,2,\ldots$ on a geometric grid of ratio $1+\epsilon$ including the small ranks individually, rounding their values down to multiples of $\epsilon$. Between consecutive grid ranks the caps change by a factor at most $1+O(\epsilon)$ because $j g_{\ell j}$ is nondecreasing. A nonincreasing sequence on this grid with a fixed number of possible values has only polynomially many possibilities in the grid length.

For the denominators use the same grid of ranks restricted to $s<m$. If $x_1=0$ the minimum is $t$. Otherwise all $X_s$ are at least $1/r$. Record
\[
        A_\ell=\min_{s<m}(s+H)/a_{\ell s}
\]
to relative precision $\epsilon$ using $O_\epsilon(\log m)$ possible values. For $v=1/r,\ldots,1$, for $t$ on a fixed grid of relative mesh $\epsilon$ in $[\eta,3]$, and for each rank cutoff $L$ on the grid record
\[
     \min\left\{4,\ \min_{s\le L}\frac{t s+Hv}{a_{\ell s}A_\ell}\right\}
\]
to relative precision $\epsilon$. All values lie between $\min(\eta,1/r)$ and four. Again the sequences in $L$ are nonincreasing. Moving a cutoff down to the previous grid rank changes the running minimum by at most a factor $1+O(\epsilon)$ since $a_{\ell s}/s$ is nonincreasing. The true normalized denominator for a list is at most three. It is the minimum of the unrounded running minima taken at each constant stretch of $X_s$, with $v$ its value and $L$ its last position. Including earlier stretches in each running minimum is valid since they carry weakly smaller values of $X_s$. This proves the approximation claim by grouping identical records and retaining one scenario in each group.

The change in~\eqref{eq:pricedlists} is $O(\epsilon/\eta)$ since the denominators are at least $\eta$ and the steps sum to at most one. Take $\epsilon$ small in terms of $\eta$. The reduced family eventually has size at most $R$. Apply~\eqref{eq:finitebranch}, observing that imposing $t\ge\eta$ costs at most $\eta$ and that $J_\pi(1)\le2$ excludes $t>3$. This proves~\eqref{eq:allbranches}.

\subsection{A lottery for every profile}
Fix a finite family and a profile. We use the minimax argument of Section~\ref{sec:one}. It suffices to respond to every distribution $q_{a\ell}$ on pairs of a rival and a scenario with a measure of the stated cost whose weighted sum of worst shortfalls is nonpositive. For this argument one may use all utility choices compatible with each pair. The maximum shortfall is convex in the measure, and each weight can be concentrated on any one pair. Equivalently, separate the convex upper set of attainable shortfall vectors from the nonpositive orthant.

Choose $\eta$ as above and fix $r$ sufficiently large in terms of $\eta$. For parameters $t$ and $B_\ell$ define
\[
    L=U_m+5\eta-t,\quad
    \overline B=\sum_{a,\ell} q_{a\ell}B_\ell,\qquad
    y_a=HL\sum_\ell q_{a\ell}B_\ell/\overline B .
\]
The response gives each name $y_a+t/H$. On a ballot write $Z_j$ for the sum of $y$ through position $j$. Round the cumulative sums $\min(1,Z_j)$ to
\[
      X_j=\lfloor r\min(1,Z_j)+U\rfloor/r
\]
with one common uniform $U\in[0,1)$. The resulting list has increments $x_j=X_j-X_{j-1}$ with $X_0=0$, at most $r$ of them positive. Let $\pi$ be the distribution of this list on a uniform ballot and the auxiliary rounding.

We can choose the parameters so that
\begin{equation}\label{eq:fixB}
       B_\ell=\mathcal B_\ell(t),\quad
       J_\pi(t)\le U_m+2\eta,\quad L\ge3\eta .
\end{equation}
Use the box $\eta\le t\le U_m+2\eta$ and $\eta\le B_\ell\le H+4$. Compute the list distribution from a point in this box, minimize $J_\pi$ on $[\eta,3]$, and return the minimizing argument and the corresponding denominators. By~\eqref{eq:allbranches} the output is in the box. The minimizer is unique. Each positive branch of the sum besides $t$ is strictly convex in $t$ where active, and zero branches alone would give a strictly increasing objective. More explicitly, at an interior point of a putative constant interval take an active choice of lengths and scenarios. Its convex function is bounded by that constant on the interval and attains it inside, impossible by strict convexity or strict increase. The map is continuous by uniqueness, compactness and continuity of the rounding probabilities. The fixed point theorem gives~\eqref{eq:fixB}.

We verify this response. On each ballot put
\[
       B_{\ell}^{\,0}=\E_U\min_{s<m}(t s+H X_s)/a_{\ell s}.
\]
Its ballot mean is $B_\ell$. It is at most the same minimum using unrounded cumulative sums, by concavity of a minimum of linear functions. For a rival at $j$ in scenario $\ell$, let $S$ be its target utility minus the utility earned by the measure on this ballot. We have
\begin{align}
 S &\le g_{\ell j}(d_\ell-Z_j-tj/H)_+,\nonumber\\
 S &\le -(1-1/m) B_\ell^{\,0}/H\qquad\text{if }Z_j\ge2 .\label{eq:paybase}
\end{align}
The first statement is the prefix bound. For the second, every prefix through $s$ has measure less the target indicator at least $t s/H+\min(1,Z_s)$. Expand utilities in prefix indicators by successive differences. The sum of those differences times the norms of the prefixes is at least one by the triangle inequality. This proves the negative bound, with the factor $1-1/m$ allowing $s=m$ by comparison with $m-1$. Thus we can subtract the baseline term from the first bound if we restore it on the positions with $Z_j<2$.

The restored part costs $O((r+1)/(HL))$ after taking the $q$-weighted mean and multiplying by $H/\overline B$. To see this, the positions with $Z_j<2$ on any ballot have total $y$-mass below two. Moreover
\[
      \E_{\rm ballot}\max_\ell B_\ell^{\,0}/B_\ell\le 1+r.
\]
For rounded lists with $x_1=0$ the individual minimum is $t$, and for all others the individual minima for a given scenario are within a factor $r$ of one another. Condition on the latter event and divide by its probability, omitting the event if it is empty. Averaging proves the bound.

Finally the positive terms in the same units are bounded by
\[
 \frac1L\,\E_{\rm ballot}\sum_j y_{a_j}
       \max_\ell\frac{g_{\ell j}(d_\ell-Z_j-tj/H)_+}{B_\ell}
      \le \frac{J_\pi(t)-t+1/(r\eta)}{L},
\]
where $a_j$ is the name at position $j$. Indeed we can first cap cumulative sums at one, since a step reaching one had zero reward. Rounding then preserves each increment in expectation and changes its coefficient by at most $1/(r\eta)$. With~\eqref{eq:fixB}, the right side is strictly below one by a fixed margin for $r$ sufficiently large in terms of $\eta$. Subtracting the mean baseline $1-1/m$ and allowing the restored part proves the claim for large $m$. The measure has total mass $H(U_m+5\eta)$.

For an arbitrary family, the inequalities for individual rivals and utilities are closed on the compact simplex of measures of this mass. Each finite subfamily is feasible by the argument above using the same upper bound $U_m$ for the full family. Compactness and then $\eta\downarrow0$ prove Theorem~\ref{th:anynorm}.

\subsection{Normalizing the top of the ballot}\label{sec:topnorm}

Consider the convention that the $k$ largest utilities sum to one. For $k$ of order $\sqrt m$, moving the cutoff by a constant factor can change the sharp leading term. The calculation also illustrates why the costs of the other ballots enter~\eqref{eq:singlenorm}.

\begin{corollary}\label{cor:topnorm}
Let $k/\sqrt m\to\rho\in(0,\infty)$, and put $D=1-1/(4C)$ as above. Over finite nonnegative lists with $\sum_j x_j\le1$, define
\[
  F(z)=\sup_x \sum_{j\ge1} x_j\big((1-X_j)/j-z\big).
\]
The optimal unrestricted distortion, divided by $\sqrt m$, tends to
\[
  \min_{u>0}\left(u+\frac{\max\{D,F(u/\rho)\}}{u}\right).
\]
This equals $2\sqrt D=0.8038967\ldots$ precisely for $0<\rho\le\rho_*$, where
\[
    \rho_*=\sqrt D/z_*=1.9265573\ldots,\qquad
    z_*=(5-\sqrt{112D-7})/8.
\]
As $\rho\to\infty$ the coefficient tends to the unit-sum coefficient $2\sqrt C$.
\end{corollary}

\begin{proof}
Here $a_j=\min(j,k)$ and $g_j=1/a_j$. Along any sequence of arguments converging to $t>0$, the maximum fraction in~\eqref{eq:singlenorm} tends to
\[
  \max\left\{\frac Dt,\ 
   \sup_x\frac{\sum_{j\ge1} x_j(1-X_j)/j}{t+(\sum_{j\ge1} x_j)/\rho}\right\}.
\]
Indeed truncating after a fixed rank $r$ costs at most $1/(r+1)$ in the numerator for large $m$ and can only reduce the denominator. If the first step tends to zero, its contribution vanishes and the other ranks give at most $D/t$, attained in the limit by lists starting at rank two with baseline length one, by~\eqref{eq:back}. If it stays bounded below, baseline lengths below $r$ cost a diverging amount. From $r$ on the truncated denominator is minimized at $k$, giving the second term. Conversely every fixed list with positive first step gives its stated ratio in the limit. This proves the formula by taking subsequences and then letting $r$ grow. The minimizing arguments stay in a compact subinterval of $(0,\infty)$ by testing rank two alone and comparing to $t=1$.

For an upper bound $u$ on both fractions the smallest feasible $t$ is $\max\{D,F(u/\rho)\}/u$. This proves the expression in the corollary. Equality with $2\sqrt D$ requires and suffices that $u=\sqrt D$ and $F(u/\rho)\le D$. The function $F$ is Lipschitz and strictly decreasing while positive, since a list with reward bounded below has total mass bounded below. It satisfies $F(0)=C$. For $.20\le z\le .22$ the optimum has
\[
     x_1=(3-2z)/7,\qquad x_2=(2-6z)/7,\qquad x_j=0\quad(j\ge3).
\]
The first two derivatives vanish, and the remaining derivatives are at most $(1-x_1-x_2)/3-z<0$. On every finite truncation the negative Hessian is positive definite. It is the sum of the diagonal with entries $1/j$ and the Gram matrix of the indicators of $[0,1/j]$. Hence $F(z)=(2-5z+4z^2)/7$ there. The root $F(z)=D$ lies inside this interval and gives $z_*$. Finally $F(u/\rho)\to C$ uniformly on compact intervals as $\rho\to\infty$, proving the last assertion.
\end{proof}

\section{What the constants measure}

The optimal unrestricted unit-sum lottery can use the entire profile to decide which candidates need additional probability. The single-ballot calculation describes its worst guarantee, even though the calculation itself never specifies a common score for each rank. The sharp unit-range bound survives a particularly severe restriction on utility. Each voter in the hard profiles simply divides the ranking into acceptable and unacceptable candidates. The location of the dividing line is hidden.

The strategyproof tradeoff comes from two different ways a candidate can matter. A candidate can receive many small shares of fixed budgets, or it can be acceptable to voters who each find many candidates acceptable. In the first case a broad set of ranks has to receive probability roughly inversely proportional to rank. In the second, the sum of utilities on a ballot grows with the number of acceptable candidates. The uniform part of the lottery benefits from this growth, so the probability needed from the ranking falls to zero at a finite cutoff. The proof measures how much of each allocation can serve the other purpose.

The three-candidate comparison in Section~\ref{sec:three} shows why the qualification about leading terms matters. With only one unknown utility per voter, separate rank counts preserve the full welfare guarantee. Incentives still restrict how the lottery can change from one profile to another.

Our general results take a supremum over electorate sizes. For three candidates, Proposition~\ref{prop:finite-lp} gives an exact rule at each size. Theorem~\ref{th:finite-rate} bounds the error, but the sharp finite-size correction and its dependence on parity remain open. The proof of Lemma~\ref{lm:groups} also leaves a bounded gap for unit sum even with an arbitrary electorate size. Determining the next term, or the full finite-$m$ value, requires a more precise account of which groups of rivals can coexist on a profile.

\section{Reproducibility and AI contribution}\label{sec:checks}

The \href{https://github.com/joshnunley/voting-incentives-and-information/tree/v2.0.0}{companion} program \texttt{checks/ratios.py} uses rational arithmetic to bracket the constants, check the recursion and the candidate-group construction, and test the inequality for simultaneous guarantees on finite grids. For the integral constant, one can sandwich the value by running~\eqref{eq:back} from terminal values zero and $1/(2(r+1))$ at position $r+1$, using $g_j=1/j$. The upper terminal value bounds the entire remaining tail by~\eqref{eq:flat}. The companion example \texttt{examples/ratio\_voting.py} constructs lotteries from rankings.

The additional program \texttt{all\_powers.py} certifies the three auxiliary bounds for the unrestricted comparison over powers and the constant in~\eqref{eq:all-p}. The program \texttt{norm\_tables.py} checks the matching tables and the welfare accounting on finite examples. The program \texttt{norm\_general.py} checks the constants in Corollary~\ref{cor:topnorm} and the derivative identities and rounding in the construction for selected instances. The programs do not certify the asymptotic estimates.

The program \texttt{three.py} checks the lower-bound combinations and the eight-voter optima by exact arithmetic. The computer-assisted proof of Theorem~\ref{th:exact} uses \texttt{cert.py} and \texttt{boxes.py}, with the polynomial routines and coefficients in \texttt{poly.py} and \texttt{approx.py}. Appendix~\ref{sec:exact} specifies the finite tests and justifies the error bounds. The program \texttt{rule.py} implements the explicit approximation. A second program, \texttt{audit.py}, recomputes the queried corner minima by rational interpolation from the six ballot masses. It reuses the subdivision and the polynomial coefficients.

\lab{Independent calculations.} Paths here are relative to \texttt{tests/}. The programs \texttt{cover.py} and \texttt{second.py} use a separate subdivision and rational Taylor bounds. The secant checks use \texttt{tubes.py}. The files \texttt{finite.py} and \texttt{finite\_direct.py} verify \texttt{finite.json} independently. The ticket check is \texttt{tickets.py}.

\lab{Formal checks.} The Lean proofs in version 2.0.0 of the companion start from the definitions of Section~\ref{sec:model}, for lotteries on labeled ballots and arbitrary admissible utilities. They prove the results of Sections~\ref{sec:one} to~\ref{sec:allnorm} for any number of candidates, with the asymptotic estimates and the numerical constants. This includes Theorems~\ref{th:main}, \ref{th:both}, \ref{th:equalintro}, \ref{th:tables}, \ref{th:unknown}, \ref{th:fullnorm}, \ref{th:fullprice} and~\ref{th:anynorm}, and Corollary~\ref{cor:topnorm} with its cutoff and its limit. For three candidates they prove Theorem~\ref{th:three}, Corollary~\ref{co:tickets}, Proposition~\ref{prop:finite-lp} and the table of finite values. They also prove Theorems~\ref{th:exact} and~\ref{th:finite-rate}, with the root and its enclosure, the exact constant and the $8/n^2$ estimate. The polynomial guide inequalities and the box cover behind these two theorems are evaluated by the Lean kernel. These evaluations do not use the output of the programs above. No computer calculation enters as an axiom.

The Lean proofs also cover statements in the text outside the numbered results. Among them are the characterization of strategyproofness through prefixes in Section~\ref{sec:model}, the common relaxation $1.3438342\ldots$ in Section~\ref{sec:sp}, the ballot lengths that keep the leading constant in Section~\ref{sec:short}, the optimum for powers near one in Section~\ref{sec:fullnorm}, and the explicit rule with the error bounds for its computation in Appendix~\ref{sec:exact}. The verification guide of the companion lists the Lean name of each statement.

The statements that an optimal rule can be computed in polynomial time still require the written proofs.

Three Lean proofs take a different route from the text. For Theorem~\ref{th:unknown} the least total price is bounded directly in three ranges of the exponent. The estimates~\eqref{eq:poweruniform} for each single power, which the text uses at this point, are proved separately. For Theorem~\ref{th:fullprice} the bounds~\eqref{eq:highchecks} come from a short argument without a grid, and the bound~\eqref{eq:lowtest} comes from integer tables that the Lean kernel checks. For Corollary~\ref{cor:topnorm} the formula~\eqref{eq:singlenorm} is bounded directly from both sides, without passing to subsequences.

Joshua Nunley proposed the research program, directed the search for general results and supplied the three-candidate separation with the $19/12$ lower bound. OpenAI Codex developed the proofs, derived the fixed point characterization, drafted the manuscript and wrote and ran the programs. Codex (GPT-6) also developed the prescribed-electorate results, midpoint argument and ticket refinement, wrote the Lean proofs of version 1.0.0 and revised the exposition. Claude (Anthropic) formalized the results for any number of candidates, the passage from labeled ballots to the three-candidate calculations, the two numerical certificates and the explicit three-candidate rule in Lean (165 of 211 modules), working from the written proofs by Codex, which wrote the remaining modules. Independent human review of the arguments remains outstanding.

\clearpage
\appendix
\section{The optimal truthful rule for three names}\label{sec:exact}

The two eight-voter profiles in Section~\ref{sec:three} determine the best possible balance between a first-place bonus and a pairwise adjustment on that electorate. For larger electorates, a third constraint matters. If a candidate wins two comparisons narrowly, the correction on one margin can be valuable on this profile but costly on a second profile. We can follow these dependencies from one margin to the next. Two families of profiles suffice to determine the sharp value. The proof that no other profile worsens it uses a finite certificate.

\subsection{Two upper bounds on a pairwise adjustment}

Use the form~\eqref{eq:three-form} and measure ballot masses in units summing to eight. We parameterize a rule and a target welfare fraction by
\begin{equation}\label{eq:truth-scale}
 19\alpha=4+e,\qquad 19\rho=12-e/6,\qquad H(x)=19g(x/8).
\end{equation}
This makes the first eight-voter constraint tight. We will prove the lower bound allowing $\alpha$ and $\rho$ to vary independently. Write
\[
 (v,l,r)=8(p_{AB}-1/2,p_{AC}-1/2,p_{BC}-1/2),\qquad
 c=1/2+e/8,\quad d=2c.
\]
Interchanging $B,C$ if necessary, take $v\le l$. For fixed margins all profiles have masses in the usual six orders given by
\begin{equation}\label{eq:mass-param}
 (4+v-z-b,\ b,\ l-v+z,\ r-l+b,\ z,\ 4-r-b-z),
 \qquad
 \begin{cases}
 m\le b\le M,\quad 0\le z\le M-b,\\
 m=\max(0,l-r),\quad M=\min(4+v,4-r).
 \end{cases}
\end{equation}
In this appendix write $f=4+v-z$, $j=r-v+b+z$, $k=4-r-b$ for the first-place masses and $t=4+l+z$ for the mass placing $A$ in the top two. Multiplying the slack in the $A$ comparison of~\eqref{eq:three-primal} by $8\cdot19$ gives
\begin{align}
 \Phi&=(15-e)(t+j+k)/3+(4+e)(ft+j^2+k^2)/8-(12-e/6)t \notag\\
 &\qquad +(t-j)H(v)+(t-k)H(l)+(j-k)H(r).\label{eq:phi}
\end{align}
When $b=z=0$ this is
\begin{align*}
 F(v,l,r)&=K(v,l,r)+(4+l-r+v)H(v)+(l+r)H(l)-(4+v-2r)H(r),\\
 K(v,l,r)&=8-3v-5l-4r+v^2/2+r^2-rv+lv/2+eE(v,l,r),\\
 E(v,l,r)&=lv/8+l/3+r^2/4-rv/4-r+v^2/8+5v/6+2.
\end{align*}
The first family has $v=-x$, $l=r=y$ with $x\ge0$. By oddness,
\begin{align}
 F(-x,y,y)&=\beta(y)+x a(y)+cx^2-(4-x)H(x),\label{eq:d-gap}\\
 \beta(y)&=(y-1)(y-8)+e(y^2/4-2y/3+2)+(4y-4)H(y),\notag\\
 a(y)&=3-5e/6+cy+H(y).\notag
\end{align}
The second has $v\ge0$ and $r=x$. Solving each inequality for $H(x)$ gives the two bounds
\begin{align*}
 D_H(x,y)&=\frac{\beta(y)+x a(y)+cx^2}{4-x},\\
 J_H(x,v,l)&=\frac{K(v,l,x)+(4+l-x+v)H(v)+(l+x)H(l)}{4+v-2x}.
\end{align*}
Set $X=[0,1.1]$. Define $T_eH(x)$ to be the infimum of the following expressions, including the second line only for $x\ge .84$.
\begin{equation}\label{eq:truth-op}
 \begin{array}{ll}
 D_H(x,y)&.8\le y\le1.1,\\
 J_H(x,v,l)&0\le v\le .18,\quad .65\le l\le .8 .
 \end{array}
\end{equation}
Every parameter choice in~\eqref{eq:truth-op} is feasible in~\eqref{eq:mass-param}. Use these formulas even on intermediate functions with $H(0)\ne0$.

\begin{theorem}\label{th:exact}
For each $e$ the operator~\eqref{eq:truth-op} has a unique bounded fixed point $H_e$. Put
\[
 e_0=.00015139814827,\qquad I=[e_0-10^{-10},e_0+10^{-10}].
\]
There is a unique $e_*\in I$ for which $H_{e_*}(0)=0$. The exact strategyproof distortion under unit range with three candidates is
\begin{equation}\label{eq:exact-value}
 D_{\rm SP}=\frac{19}{12-e_*/6},\qquad
 1.5833366626955<D_{\rm SP}<1.5833366627000 .
\end{equation}
One rule attaining this worst-case guarantee simultaneously at every electorate size uses~\eqref{eq:three-form} and~\eqref{eq:truth-scale} with $e=e_*$, $H=H_{e_*}$ on $X$. Continue $H$ to the right by $H(1.1)+.65(\min(x,2)-1.1)$ and to negative arguments by oddness.
\end{theorem}

\lab{Contraction.} Equip bounded functions on $X$ with the norm $\|h\|_w=\sup_X|h|/w$, where $w=.24$ on $[0,.18]$, $.41$ on $[.65,.8]$ and $1$ elsewhere. The absolute coefficient of $H(y)$ in $D_H$ is $|4y+x-4|/(4-x)$. With weights, the Lipschitz constants on the three parts of $X$ are bounded respectively by
\[
 \frac{.8}{3.82\cdot.24},\qquad
 \frac{1.2}{3.2\cdot.41},\qquad \frac{1.5}{2.9}.
\]
For $J_H$ the bound is $(3.7\cdot.24+1.9\cdot.41)/1.8$, since each coefficient is largest at $v=0,l=.8,x=1.1$. Taking infima preserves the common bound $.93$. This proves existence and uniqueness.

\subsection{Which constraints determine the value?}

We isolate the part of the recursion on which both bounds are increasing functions of their inputs. All decimals used in inequalities are rational numbers.

\begin{lemma}\label{lm:localization}
For $e\in I$ the fixed point is Lipschitz. The following table gives its ranges, its almost everywhere derivative bounds and the only possible minimizing arguments on four intervals.
\[
\begin{array}{c|c|c|c|l}
 & x&H_e(x)&H_e'(x)&\text{minimizers}\\ \hline
 X_1&[.05,.09]&[.066,.124]&[1.30,1.45]&D,\ y\in\mathrm{int}\, X_4\\
 X_2&[.69,.76]&[1.14,1.30]&[2,2.3]&D,\ y\in\mathrm{int}\, X_3\\
 X_3&[.84,.90]&[1.47,1.62]&[2.2,2.5]&D,\ y\in\mathrm{int}\, X_3\\
 X_4&[.99,1.02]&[1.71,1.76]&[1.05,1.40]&J,\ (v,l)\in\mathrm{int}\,(X_1\times X_2)
\end{array}
\]
On $[0,.05]$ only $D$ with $y\in\mathrm{int}\,X_4$ can minimize, and at zero $1.005<y<1.008$. Also $|H_{e_0}(0)|<1.1\cdot10^{-11}$.
\end{lemma}

We prove these estimates below using rational polynomial bounds. First we show why they locate the optimum.

\lab{Existence of the root.} Restrict the operator to the four intervals using the closed argument sets in the last column, and adjoin $x=0$ with $y\in[1,1.02]$. It is still a contraction and Lemma~\ref{lm:localization} identifies its fixed point. Now the coefficient $4y+x-4$ is nonnegative throughout the restricted recursion. Both coefficients in $J$ are positive. Throughout this recursion $E\ge1$ at the indicated arguments of $F$. For $D$ use
\[
 E(-x,y,y)=2+y^2/4-2y/3+xy/8+x^2/8-5x/6 .
\]
For example its minimum on $X_3\times X_3$ is at $x=y=.90$. The remaining intervals give the same lower bound by substitution or monotonicity. For $J$ one can drop the positive terms except $2+l/3$. The restricted recursion is therefore order preserving, and increasing $e$ by $\delta>0$ increases every output by at least $\delta/4$ at fixed input. Iterating from the old fixed point proves the same increase for the new fixed point. Dependence on $e$ is continuous by contraction. The bound at $e_0$ proves existence and uniqueness of the root in $I$ and gives~\eqref{eq:exact-value}'s numerical interval.

\lab{Lower bound with electorate-dependent rules.} Suppose a family of strategyproof rules guaranteed a common $\rho$ strictly above $\rho_*=(12-e_*/6)/19$. Symmetrize separately for every electorate size. In~\eqref{eq:three-form} the lower swaps have nonnegative gains, so $g$ is nondecreasing. Summing the upper gains and testing the last candidate on a unanimous profile give
\[
 -2g(1/2)\le\alpha,\qquad \alpha+6g(1/2)\le1.
\]
These bounds give compact ranges for all the parameters. Along electorate sizes $n=j!$ extract a diagonal subsequence on which $\alpha$ and the values of $19g(x/8)$ at every rational $x\in[-4,4]$ converge. Call the limits $\bar\alpha,\bar H$. Every rational profile occurs eventually, so its inequalities hold in the limit. In particular $\bar H(0)=0$, and the first eight-voter profile forces $\bar\alpha\le4-6\rho<\alpha_*=(4+e_*)/19$.

Test all rational profiles in the restricted recursion. Replacing $\bar\alpha$ by $\alpha_*$ at fixed welfare target increases the scaled slack, since its coefficient in units of $19\alpha$ is $E-(4+l)/6>0$. Replacing $\rho$ by $\rho_*$ gains an additional $19(\rho-\rho_*)(4+l)$, uniformly positive. Consequently $\bar H$ is strictly below its image by the restricted operator at $e_*$ with rational arguments only, with a uniform positive gap. That operator is an order preserving contraction even on bounded functions on the rational points. Its fixed point is the restriction of $H_{e_*}$, by continuity and density. Iterating from $\bar H$ gives $\bar H(0)<H_{e_*}(0)=0$, a contradiction. This argument requires no regularity of the competing rules as the electorate changes. Theorem~\ref{th:finite-rate} gives a second proof with an explicit bound at each sufficiently large size.

\subsection{A rational certificate for the fixed point}\label{sec:guide}

\lab{Verification method.} We give the finite inequalities and the error estimates separately. The coefficients in \texttt{approx.py} are integer lists in increasing order, divided by $10^{15}$. Use centers $0,.8,1$ for $A,B,C$, respectively. Let
\[
 p=.639221998607,\qquad q=.90165299595258,\qquad
 P(x)=
 \begin{cases}
 A(x)&0\le x\le p,\\
 B(x)&p<x\le q,\\
 C(x)&q<x\le1.1.
 \end{cases}
\]
Here $P(0)=0$ and both jumps have size below $10^{-13}$. Use the same centers $0,.8,1,1$ for the four trial polynomials $R,S,V,L$ (lists \texttt{RA}, \texttt{RB}, \texttt{V}, \texttt{L}). The programs \texttt{cert.py} and \texttt{tubes.py} check the univariate bounds below. To certify $Q\ge0$ on $[a,b]$, \texttt{poly.py} tests the coefficients of $(1+t)^{\deg Q}Q((a+bt)/(1+t))$ for nonnegativity. It bisects the interval if needed. Clearing positive denominators leaves integer tests. We include both endpoint limits of the polynomial pieces in these checks.

\lab{Residual at $e_0$.} Use the gaps $G_D=(4-x)(D_P-P(x))$ and $G_J=(4+v-2x)(J_P-P(x))$. They are the left sides of the two profile tests. Use $\eta=10^{-12}$ and $\gamma=10^{-7}$.

\begin{enumerate}
\item Split $D$ at $y=q$ into pieces using $B$ and $C$ for $P(y)$. On the extended intervals $[.8,.925]$ and $[.84,1.1]$, respectively, their second derivatives in $y$ satisfy
\[
 4c+8P'(y)+(4y+x-4)P''(y)\ge8,
\]
where $P$ here denotes the corresponding polynomial. The test is affine in $x$, so the endpoints suffice.

On the $C$ piece try $y=R(x)$ for every $x$. On the $B$ piece try $y=S(x)$ for $x\ge .47$. Each trial is in the extended interval, has absolute first derivative of the gap at most $\gamma$ and gap at least $-\eta$. The trial $R$ is in $[q+\eta,1.1]$ and gives gap at most $\eta$ for $0\le x\le p$. The trial $S$ is in $[.8,q]$ and gives gap at most $\eta$ for $p\le x\le q$. For $x\le .47$ the $B$ gap has nonpositive derivative at $q$ and value at least $10^{-4}$ there.

\item In $G_J$ first use $C(x)$ in place of $P(x)$ throughout. The Hessian in $v,l$ is
\begin{equation}\label{eq:j-hessian}
 \begin{pmatrix}
 2c+2A'(v)+(4+l-x+v)A''(v)&c+A'(v)\\
 c+A'(v)&2B'(l)+(l+x)B''(l)
 \end{pmatrix}.
\end{equation}
On $[-.04,.18]\times[.65,.81]$ the bounds on $A',A'',B',B''$ are $[1.2,1.5],[.75,1.1],[2,2.3],[1.3,1.7]$. The matrix dominates three times the identity. The trial $(V(x),L(x))$ lies in this extended rectangle and in the feasible rectangle for $x\ge q$. At this trial each partial derivative has absolute value at most $\gamma$. The absolute gap is at most $\eta$ for $x\ge .89$ and $\gamma$ for $.84\le x\le .89$.

Returning to $P(x)$ adds $(4+v-2x)(C(x)-B(x))$ for $x\le q$. The difference $C-B$ is at least $.01$ up to $.89$ and at least $-\eta/4$ through $q$, starting at $.84$ in both cases.
\end{enumerate}

A function with Hessian at least $\lambda$ times the identity can drop from a trial by at most $\|\nabla G\|^2/(2\lambda)$. The extended intervals let us apply this even when the trial is outside the original piece. Thus both gaps are everywhere at least $-2\eta$, and for every $x$ the infimum of the available gaps is at most $\eta$. Dividing by the denominators and weights gives
\[
 \|T_{e_0}P-P\|_w\le3\cdot10^{-12}.
\]
Here the product of weight and denominator is at least $.24\cdot3.82$ for $D$ and $1.8$ for $J$. Changing $e$ within $I$ from $e_0$ changes the image by at most $6\cdot10^{-10}$ in this norm, using $|E|\le4$. Summing the geometric series gives
\begin{equation}\label{eq:guide}
 \|H_{e_0}-P\|_w<4.3\cdot10^{-11},\qquad
 \|T_e^sP-P\|_w,\ \|H_e-P\|_w<10^{-8}\quad(s\ge0,\ e\in I).
\end{equation}
The weight at zero gives the claimed estimate there.

\lab{Minimizer locations.} At a minimizing argument for any of these iterations or the limit, the corresponding guide gap at $e_0$ is at most $10^{-7}$. Indeed, the gap with the new iterate in the subtracted term is zero, and the sum of absolute coefficients of function values in either gap is below nine. The same reasoning applies to limits of minimizing sequences. By the preceding curvature estimates the argument must be within $.001$ of the corresponding trial. At distance $u\ge.001$ the lower bound
\[
 -2\eta-\sqrt2\gamma u+3u^2/2>10^{-7}
\]
already excludes it. The $J$ trial below $.89$ is excluded by the correction $C-B$.

The remaining exclusion tests in \texttt{cert.py} are as follows. The $C$ trial gap for $D$ is at least $10^{-4}$ for $x\ge.69$, and the $B$ trial gap is at least $10^{-4}$ for $x\ge.903$. On $[.84,.90]$, $C-B\ge10^{-4}$ excludes $J$. The ranges of the trials are
\[
\begin{array}{c|c|c}
 &x&\text{range}\\ \hline
 R &[0,.09]&[.992,1.008]\\
 R &0&[1.006,1.007]\\
 S &[.69,.90]&[.85,.89]\\
 V &[.99,1.02]&[.064,.084]\\
 L &[.99,1.02]&[.713,.728].
\end{array}
\]
These prove the locations in Lemma~\ref{lm:localization}. Each envelope in~\eqref{eq:truth-op} is Lipschitz in $x$ for bounded input, by the uniform bound on partial derivatives with arguments held fixed. The exclusion of $J$ near $.84$ makes the combined envelope Lipschitz as well. Thus every iterate after $P$ and the fixed point are continuous, so the fixed point has actual minimizers. The guide ranges checked in \texttt{cert.py} with $10^{-4}$ to spare give the stated value bounds.

\lab{Slopes.} Write the gap for each action as its numerator minus $D_xH_e(x)$, where $D_x$ is the action's denominator. At an interior differentiability point a minimizing action touches the envelope from above. The derivative there is $N/D_x$ with
\begin{align}
 D:\quad &N=3-5e/6+cy+2cx+H_e(y)+H_e(x),\notag\\
 J:\quad &N=2x-4-v+e(x/2-v/4-1)-H_e(v)+H_e(l)+2H_e(x).\label{eq:derivatives}
\end{align}
Here are the full slope tests. Besides the four rows of Lemma~\ref{lm:localization}, use
\begin{equation}\label{eq:slope-wide}
\begin{array}{c|ccccc}
 x&[0,1.1]&[0,.004]&[.75,.90]&[.90,1.1]&[.903,1.1]\\ \hline
 [L,U]&[0,4]&[1.30,1.36]&[2.1,2.45]&[1,2.45]&[1,1.42]
\end{array}
\end{equation}
On each intersection with a guide piece, substitute the trial arguments and their polynomials into $N,D_x$ at $e_0$, using the current piece for the parent. The program \texttt{tubes.py} checks $N-LD_x,UD_x-N\ge .001$ for $D$ and $\ge .004$ for $J$. It includes $R$ through $.69$, $S$ from $.47$ through $.903$, and $J$ from $.90$ onward, omitting excluded singleton intersections. The curvature estimates above actually give distances below $.0002$ for $D$ and $.0004$ for $J$ whenever the guide gap is at most $10^{-7}$. Indeed completing squares leaves $3u^2-\eta-\gamma^2/4$ for $D$ and $u^2-2\eta-\gamma^2$ for $J$ above $.89$. The trial-to-argument change of either test is at most
\[
 (.501+2.6)\cdot .0002\quad\text{or}\quad
 (1+e_0/4+1.5+4+2.3)\cdot .0004,
\]
respectively. This uses the extended polynomial slope bounds in the checks. At least $.0002$ remains in both cases. Changing $P,e_0$ to $H_e,e$ costs less than $.000001$. Integration gives the same slope bounds on all secants in the indicated intervals.

The formal proof uses a direct secant argument. At a fixed action let $g(x)$ denote its gap for $H_e$. One has
\[
 g(y)-g(x)=(y-x)\{N(x)+\lambda(y-x)\}
             -D_y(H_e(y)-H_e(x)),\qquad \lambda\in\{c,2c\}.
\]
For $|y-x|\le10^{-5}$, the change in the linear test from $\lambda(y-x)$ and the new denominator is at most $10^{-4}$. Apply the identity to actions arbitrarily close to minimizing at each endpoint. Such actions have guide gap below $10^{-7}$, and an active $J$ is available at both endpoints. Using nonnegativity at the opposite endpoint and then subdividing longer intervals gives the asserted slopes, including Lipschitz continuity before invoking existence of minimizers.

\subsection{Curvature near the critical margin}

A small margin can reverse sign. To control both signs we compare two binding constraints with the constraint at their midpoint. This uses only secants and the affine dependence on response values.

\begin{lemma}\label{lm:h-convex}
Put $H=H_{e_*}$ and $e=e_*$. On $X_i$ one has
\[
 \delta(x,x'):=H(x)+H(x')-2H((x+x')/2)\ge k_i(x-x')^2,
 \qquad k=(.1875,.3,0,0).
\]
In particular $H$ is convex on $X_4$.
\end{lemma}
\begin{proof}
Use $w_i=(.16,.225,1,1)_i$. These are weights for the restricted comparisons only. On the full domain we still use the original weights. Let $M$ be the least nonnegative number for which the displayed inequalities hold with $-w_i M$ added to the right. It is finite by boundedness. We show that $.52M$ also works.

Take any two parents in the same interval and choose minimizing children on the prescribed intervals. Bars denote midpoints. Use $X=x-x'$ for the difference of the parents and $s$ for their secant slope. For coincident points take any slope from the corresponding row. In the $D$ case let $Y=y-y'$ and $t$ be the child's difference and slope. The two endpoint gaps vanish, and the midpoint gap is nonnegative. Subtract twice the latter from the sum of the former, and multiply by two. Expanding gives
\begin{align*}
 2(4-\bar x)\delta(x,x')&\ge
 2(4\bar y+\bar x-4)\delta(y,y')+Q_D,\\
 Q_D&=(c+s)X^2+(2c+4t)Y^2+(c+t)XY .
\end{align*}
Here $Q_D\ge 2(4-\bar x)k_iX^2$. To check this, use $|XY|\le X^2/8+2Y^2$ and the corresponding rows for $s,t$ in Lemma~\ref{lm:localization}, with $.5\le c\le.51$. For instance on $X_1$ the resulting coefficient of $X^2$ is at least $1.8-1.91/8$, exceeding $2\cdot3.95\cdot.1875$.

For $J$, put $V=v-v'$, $L=l-l'$ with slopes $u,t$. Set $A=4+\bar l-\bar x+\bar v$ and $B=\bar l+\bar x$. The corresponding inequality is
\begin{align*}
 2(4+\bar v-2\bar x)\delta(x,x')&\ge 2A\delta(v,v')+2B\delta(l,l')+Q_J,\\
 Q_J&=(c+u)V^2+tL^2+(2c+2s)X^2\\
 &\quad +(c+u)VL-(2c+u+s)VX+tLX.
\end{align*}
In $Q_J+2Ak_1V^2+2Bk_2L^2$ the diagonal coefficients are at least $3.195,3.008,3.1$ in the order $V,L,X$. The absolute mixed coefficients are at most $1.96,3.87,2.3$ in the displayed order. Bounding each product by the mean of the two squares proves nonnegativity.

The child coefficients are nonnegative. After division by the parent denominator, their weighted sums relative to the parent's weight are at most $.52$ by the four explicit ratios in the proof of Theorem~\ref{th:finite-rate}. Thus the two inequalities give the claimed improvement, forcing $M=0$. Continuity extends midpoint convexity to convexity.
\end{proof}

For $r,y\in X_4$ we also have $\delta(r,y)\le 3(r-y)^2$. Indeed freeze a minimizing action at their midpoint and apply the quadratic support bound in the proof of Theorem~\ref{th:finite-rate} at both endpoints. That bound uses only localization and the fixed point. Now $\beta\ge0$ on $X_4$ by the parent-zero constraint. Writing $m=(r+y)/2$ gives
\begin{align*}
 \beta(r)+\beta(y)-2\beta(m)
 &=c(r-y)^2+2(r-y)(H(r)-H(y))+(4m-4)\delta(r,y)\\
 &\ge (.5+2\cdot1.05-.04\cdot3)(r-y)^2\ge2(r-y)^2.
\end{align*}
For $0\le v\le.05$ let $y\in X_4$ minimize $D$ at $v$. Adding the vanishing gap there and using $|a(r)-a(y)|\le2|r-y|$ gives
\begin{align}
 F(v,r,r)&=\beta(r)+\beta(y)-v(a(r)-a(y))+2cv^2+2vH(v)\notag\\
 &\ge2(r-y)^2-2v|r-y|+v^2\ge0.\label{eq:opposite}
\end{align}
We use the odd extension and the linear continuation from Theorem~\ref{th:exact} in the rest of the proof.

\subsection{Feasibility on every profile}\label{sec:global-sp}

The proposed lottery sums to one by oddness. It is nonnegative since $H(4)\le1.863+.65\cdot.9=2.448$ and $6H(4)\le15-e$. Its strategyproofness follows from $\alpha\ge0$ and monotonicity of $H$. A changed first-place report moves the bonus away from the true favorite. Each reversed comparison transfers probability toward the less preferred name in that comparison.

It remains to prove $\Phi\ge0$. Expansion of~\eqref{eq:phi} gives
\begin{align*}
 \Phi&=F(v,l,r)+bU+db^2+z(W+db),\\
 U&=2H(r)-H(v)+H(l)+d(2r-v-4),\\
 W&=H(r)+H(l)-e/2+c(2r-l-v)-2.
\end{align*}
For fixed $b$ check both endpoints of $z$. At $z=M-b$ the quadratic terms cancel, so only $b=m,M$ matter. The second is already included at $z=0$. We handle three regions analytically, then give a finite cover of the rest.

\lab{The second family.} Suppose $z=0$, $0\le v\le.18$, $.65\le l\le.8$ and $.84\le r\le1.2$. Here $U>0$, using $H(.84)>1.47$, $H(.18)<.26$ and $H(.65)>1.06$. Thus $b=0$ is worst. Through $r=1.1$ the $J$ constraint gives $F\ge0$. Beyond it $F$ increases in $r$. Its derivative is
\[
 2r-4-v+e(r/2-v/4-1)-H(v)+H(l)+2H(r)-.65(4+v-2r)>0,
\]
using $H(1.1)>1.86$.

\lab{The first family and small positive margins.} Take $z=0$, $.75\le l\le1.1$, $.8\le r\le1.1$, and either $-1.1\le v\le0$ or $0\le v\le.05$ with $r\in X_4$. Again $U>0$, so take $b=m$. At $l=r$ use $D$ for $v\le0$ and~\eqref{eq:opposite} for $v\ge0$. When $l\ge r$, differentiating with $b=l-r$ gives
\[
 -cv-5+e/3+2(H(l)+H(r))+d(2l-4)+2lH'(l)>0.
\]
Indeed $H(.8)>1.38$ and $H(.9)>1.61$. Use~\eqref{eq:slope-wide} with $H'\ge2.1$ below $.9$ and $H'\ge1$ above.

When $l\le r$ use this argument only on boxes for which the following test succeeds. Write $\bar v,\bar r$ for the upper ends of their coordinate intervals and $\underline l$ for the lower end of the $l$ interval. Set $a=.51$ for $\bar v>0$ and $.50$ otherwise. Use $L=2.45$ for $\underline l<.903$ and $L=1.42$ otherwise. Test
\begin{equation}\label{eq:box-slope}
 a\bar v+\widetilde P(\bar v)+\widetilde P(\bar r)-5+2\bar r L+.0001<0 ,
\end{equation}
where $\widetilde P$ is the rounded guide defined below. This ensures
\[
 \partial_l F=cv-5+e/3+H(v)+H(l)+(l+r)H'(l)<0
\]
almost everywhere along the segment from $l$ to $r$.

\lab{The all-tied profile.} Suppose $b=m,z=M-m$ and all three margins have absolute value at most $.004$. Write $a,b,u,w$ for the masses of $ABC,ACB,BCA,CBA$ and $x=j-4$. By~\eqref{eq:mass-param}, $a,b,u,w\le.008$ and $x=r$ or $-v$. Now $v=-x-w$, $l=x+a+b-u$ and $r=x+a$. Put $s=a+b$, $h=u+w$. Then
\begin{align*}
 \Phi={}&(4-h-x)H(v)+(4+s+x-h)H(l)+(2x+s)H(r)\\
 &+d(x^2+s^2/2-sh/2+sx)+(-5+e/3)s+(7+e/6)h.
\end{align*}
Scale $a,b,u,w$ from zero to their given values at fixed $x$. All margins stay within $[-.004,.004]$. There $|H|\le.006$ and $1.30\le H'\le1.36$ almost everywhere. The partial derivatives in $a,b$ are bounded below by $3.98\cdot1.30-5-.012-.013-.024\cdot1.36>0$, and in $u,w$ by $7-4.02\cdot1.36-.012-.009>0$. These estimates also follow by difference quotients at exceptional points. At the starting point $\Phi=dx^2+4xH(x)\ge0$.

\lab{Finite cover.} Here is the complete test implemented by \texttt{boxes.py}. Split $[-4,4]^3$ at zero, $\pm p,\pm q,\pm1.1,\pm2$ in each variable. Use the four choices of affine formulas for $m,M$, in each case with
\[
 (b,z)=(m+\tau(M-m),0),\quad 0\le\tau\le1,\qquad
 \text{or}\qquad (b,z)=(m,M-m).
\]
Discard a box if the interval bounds contradict $v\le l$, the chosen formulas for $m,M$, or $m\le M$. A box covered by one of the preceding three arguments is finished. Otherwise test its eight corners, extending the chosen affine formulas to all corners even outside the feasible part. Extend $P$ as for $H$. Use $\widetilde P$ at each corner by rounding down in units of $10^{-14}$ on positive arguments, then using oddness. The linear extension can incur two such errors.

At each corner substitute $\widetilde P$ for $H$ and minimize $\Phi$ over $\tau$ if present. This is a convex quadratic, so check the endpoints and the stationary point if interior. Test both endpoints of $I$ since $\Phi$ is affine in $e$ at fixed $\tau$. For box widths $\Delta_i$, require that every resulting lower bound be at least
\begin{equation}\label{eq:padding}
 10^{-6}+5\sum_{i=1}^3\Delta_i^2.
\end{equation}
If the test fails, split a longest side at the midpoint rounded down to the grid and recurse.

To see why this suffices, take any feasible point and fixed $\tau$. Replace $H$ by the secant between the two \emph{rounded} guide values on each coordinate interval. The absolute error there is at most $2\cdot10^{-8}+2.5\Delta_i^2/8$. This follows from~\eqref{eq:guide}, the jump and rounding bounds, and the secant error formula with $|P''|\le2.5$ on the relevant piece. Each multiplier in $\Phi$ at the feasible point has absolute value at most eight.

After substitution, $\Phi$ is quadratic in the three coordinates. On each axis the changes of $f,j,k,t$ from one endpoint to the other are bounded by the width $\Delta_i$. This follows by checking $\tau=0,1$ in the affine formulas. The single changing response varies by at most $2.51\Delta_i$, tested directly by the independent cover. Thus the quadratic coefficient on that axis, parameterized by $[0,1]$, is at most $(3\cdot.51+2\cdot2.51)\Delta_i^2<8\Delta_i^2$. A quadratic with this upper bound on its leading coefficient lies at most $2\Delta_i^2$ below its secant. Apply this successively along all three axes, including extrapolated lines outside the feasible set. The total loss is at most $48\cdot10^{-8}+4.5\sum_i\Delta_i^2$, within~\eqref{eq:padding}.

The test terminates in all eight cases. A separate implementation, \texttt{cover.py}, adds cuts at $\pm .84$, rounds midpoints up, and chooses the last longest side. It verifies its own partition, including the rounded secant bound just used. It evaluates scores from ballots and obtains the minimum from the values at $\tau=0,1/2,1$. Either partition suffices when its secant bounds hold. For the arithmetic, coordinates have scale $S=10^{14}$ and slacks scale $24S^3$. If $u=4S^2(U+2dm)$ is the scaled linear coefficient at $b=m$ and the quadratic has an interior minimum, add $\lfloor-3u^2/(2(4S+Se))\rfloor$ to the scaled slack there. This rounds the lower bound outward. The rest of the test uses integer products and comparisons. This proves feasibility for all real frequencies, completing Theorem~\ref{th:exact}.

\subsection{Evaluating the rule}

The fixed point definition allows arbitrary precision. For example, iterate on a rational grid containing the interval endpoints in~\eqref{eq:truth-op} and the desired argument. Restrict each infimum to grid points. This is again a $.93$ contraction. On the fixed point the loss in each minimization is $O(\Delta)$ for mesh size $\Delta$, uniformly for $e\in I$. Indeed~\eqref{eq:derivatives} gives a Lipschitz bound of four on $X$, using $|H_e|\le2$ and the argument ranges. Each partial derivative in a minimizing coordinate of $D$ or $J$ is then bounded in absolute value by $30$ wherever it exists, by their formulas. Thus $60\Delta/(.24\cdot .07)$ bounds the weighted error after convergence on the grid. The iteration error itself is at most the last residual divided by $.07$. Bisection for $e_*$ can use the proved lower slope $1/4$ of $H_e(0)$, so a small certified absolute residual at zero also gives a small interval for the root.

For a direct rational implementation, use $e_0$ and translate the pieces $B,C$ of $P$ vertically to remove the two jumps, leaving $A$ fixed. Use the same extension as for the optimal rule. The largest translation is below $2\cdot10^{-13}$. The resulting response is nondecreasing, gives nonnegative probabilities and satisfies~\eqref{eq:guide} up to the translation error. Each winning probability differs from the optimum by less than $1.1\cdot10^{-9}$, so expected welfare decreases by at most $3.3\cdot10^{-9}$ times maximum welfare. Thus \texttt{rule.py} gives a strategyproof rule with distortion below $1.583336672$ by rational arithmetic alone.

\subsection{The optimum for a prescribed electorate}\label{sec:finite-rate}

The value in Theorem~\ref{th:exact} allows a separate rule at every size. How far can the optimal guarantee for a single size be from that value? The half step in the grid for odd electorates is relevant here. We use both signs of the smallest margin to remove its first-order effect.

\begin{theorem}\label{th:finite-rate}
For three candidates under unit range let $\rho_n$ be the supremum of the welfare fractions guaranteed by strategyproof rules with $n$ voters. Put $\rho_*=(12-e_*/6)/19$. Then
\[
        0\le \rho_n-\rho_*\le \frac{8}{n^2}
                  \qquad (n\ge 4000).
\]
In particular $D_{\rm SP}-1/\rho_n=O(n^{-2})$ through both parities.
\end{theorem}

\begin{proof}
The rule in Theorem~\ref{th:exact} gives the first inequality. Fix any guarantee $\rho\ge\rho_*$ on this electorate, symmetrize, and use~\eqref{eq:three-form}. Write
\[
 h=4/n,\quad \mathcal G=\{-4+2hi:0\le i\le n,\ i\in\mathbb Z\},\quad
 d_0=\begin{cases}0& n\text{ even},\\ h& n\text{ odd}.\end{cases}
\]
Use $G(x)=19g(x/8)$ on $\mathcal G$ and $H=H_{e_*}$ on $X$. The swap and unanimity bounds in the lower bound proof give $\alpha\le1$ and $0\le G(x)\le 19/4$ at nonnegative grid points. Set
\[
 A=(19\alpha-4-e_*)_+,\quad R=19(\rho-\rho_*),\quad
 M=\max\left(\{0\}\cup
 \left\{\frac{G(x)-H(x)}{w(x)}:
         x\in\mathcal G\cap\bigcup_{i=1}^4 X_i\right\}\right).
\]
For these four intervals only, take $w=(.16,.225,1,1)$ in order. The smaller argument sets allow a stronger contraction than on all of $X$. Call the argument $x$ at which the response is evaluated the parent, and the minimizing $y$ in $D$ or pair $(v,l)$ in $J$ its children. In this proof $\beta_G,a_G,F_G$ mean the formulas for the optimal parameters $e_*,\rho_*$ evaluated with the competing response $G$.

\lab{The comparisons available on the grid.}
At $b=z=0$ the four possibly nonzero masses in~\eqref{eq:mass-param} are $4+v,l-v,r-l,4-r$. When $v\le l\le r$ are grid points these are nonnegative multiples of $8/n$. Thus the $D$ and $J$ comparisons of the restricted recursion are genuine elections whenever the parent and child arguments are on the grid. We also use $v=\pm d_0$ and $l=r=y\in[1,1.02]\cap\mathcal G$. On all these sets $0\le E(v,l,r)-(4+l)/6\le1$, by the bounds in the root argument and direct substitution. For the upper bound in $D$, put $x=-v$ and use
\[
 4/3+y^2/4-5y/6+xy/8+x^2/8-5x/6.
\]
It decreases in both variables for $-.001\le x\le .90$, $.84\le y\le1.02$. For $J$ use $.99\le r\le1.02$, $0\le v\le.09$, $0\le l\le.76$ in the individual terms. This is the coefficient of $19\alpha$ at fixed target. Testing these elections therefore gives
\begin{equation}\label{eq:lattice-test}
                 (4+l)R\le F_G(v,l,r)+A.
\end{equation}

\lab{Rounding an active comparison.}
We claim that rounding each minimizing child argument to a nearest grid point makes the slack $F_H$ at most $26h^2$ for $D$ and $64h^2$ for $J$. Here the parent lies in one of the four intervals, or is zero with the $D$ comparison. In the latter case the claim just says $\beta_H(y)\le26h^2$ at the rounded child. We do not require zero itself to be on the grid.

By the trial ranges and the $.001$ exclusion in Section~\ref{sec:guide}, each minimizing child has distance at least $.001$ from the ends of its prescribed interval, using $[1,1.01]$ at parent zero. Thus the rounded child and its reflection through the minimizer at one quarter of the displacement stay inside, since $h\le .001$.

For any child $u$ freeze a minimizing choice in its own recursion, giving an upper bound on $H(t)$ on the child's interval with equality at $u$. This is a quadratic divided by $D-m(t-u)$, with denominator at least $1.8$, $m\in\{1,2\}$ and quadratic coefficient $\lambda\le2$. Its derivative $s$ at $u$ has $|s|\le4$ by the formulas in~\eqref{eq:derivatives} at fixed arguments. Subtracting its tangent gives exactly $(\lambda+ms)(t-u)^2/(D-m(t-u))$. Hence
\[
                   H(u+z)\le H(u)+s z+6z^2 .
\]
No differentiability of $H$ at the child is needed. All child coefficients are nonnegative in the restricted comparisons. With the parent fixed, let $S(z)$ denote the slack after perturbing its one or two children by $z$, with $S(0)=0$. Substitution gives, for a linear form $L$,
\[
                 0\le S(z)\le L(z)+C\|z\|_\infty^2,\qquad C_D=20.1,\quad C_J=50 .
\]
Indeed in $D$ the quadratic coefficient of the polynomial part is $2c\le1.02$, the slope term costs at most $4\cdot4$ and the response coefficient is at most $.5$. In $J$ the quadratic part is $c(z_v^2+z_v z_l)$, the two slope terms cost at most $8+4$, and the response coefficients are at most $4$ and $2$. All these costs multiply $\|z\|_\infty^2$. For the rounding displacement $z$, add four times the upper bound at $-z/4$. The linear terms cancel and $S(-z/4)\ge0$. Thus $S(z)\le(5/4)Ch^2$, as claimed.

\lab{Propagation through the four intervals.}
At an active grid parent $x$, use the rounded comparison. Its slack contains the parent response with coefficient $-D_x$, where $D_x$ is the denominator in $D$ or $J$. The change due to its children is at most $.52 D_x w(x)M$, and $D_x w(x)\ge.62$. For $D$, the three weighted ratios are bounded above by
\[
 \frac{.17}{3.91\cdot.16},\qquad
 \frac{.36}{3.24\cdot.225},\qquad
 \frac{.50}{3.10}.
\]
For $J$ use $(3.86\cdot.16+1.78\cdot.225)/2.01$. Applying~\eqref{eq:lattice-test} and taking the positive maximum gives
\begin{equation}\label{eq:grid-M}
 M\le .52 M+(64h^2+A)/.62,\qquad M\le3.5(64h^2+A).
\end{equation}
For the rounded child $y$ at parent zero, $1\le y\le1.01$. The coefficient $4y-4$ belongs to $[0,.04]$, giving $\beta_G(y)\le26h^2+.04M$.

\lab{The smallest margin.}
Put $u=G(d_0)$. Use only the ballots $BAC,CAB$ with respective masses $4+d_0,4-d_0$. Candidate $A$ is second throughout, and its two pairwise adjustments cancel. The welfare fraction against $A$ is
\[
        2/3-\alpha/6+\alpha d_0^2/32+d_0 u/38 .
\]
It must be at least $\rho_*$. Consequently $A\le(3/16)(19\alpha)d_0^2+3d_0u$ when $A>0$. Since $19\alpha\le4.01+A$, we have $A\le h^2+3hu+.001A$ in either case. Test the two signs of $d_0$ at the same rounded $y$. By~\eqref{eq:lattice-test},
\begin{align*}
 5R&\le\beta_G(y)+d_0a_G(y)+c d_0^2-(4-d_0)u+A,\\
 5R&\le\beta_G(y)-d_0a_G(y)+c d_0^2+(4+d_0)u+A.
\end{align*}
Here $a_G(y)\le9$ and $c\le1$. The first inequality and~\eqref{eq:grid-M} give $3.99u\le36h^2+2A+9h$. Substituting in the bound for $A$ and using $h\le .001$ gives $A\le8h^2$. Now multiply the two inequalities by $(4+d_0)/8$ and $(4-d_0)/8$ and add. This gives
\[
 5R\le \beta_G(y)+(c+a_G(y)/4)d_0^2+A
       \le 26h^2+.04M+(1+9/4)h^2+A \le 47.5h^2 .
\]
Thus $\rho-\rho_*\le9.5h^2/19=8/n^2$. The bound is uniform in $n$ and need not have the sharp coefficient.
\end{proof}

\end{document}